\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\Pp}{P^{+}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\tz}{\theta_{0}}
\newcommand{\tn}[1]{\texttt{#1}}

\begin{document}

\title[Carmichael numbers in short intervals and residue classes]{Carmichael numbers in short
intervals and in residue classes under the generalised Riemann hypothesis}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 25 December 2026; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25622087}{10.5281/zenodo.25622087}}


\begin{abstract}
Assume the generalised Riemann hypothesis for Dirichlet $L$-functions. We prove that for every
$\eps>0$ and all large $x$ the interval $(x,\,x+x\exp(-(\frac12-\eps)\log x/\log\log x)]$ contains
at least $x^{1/2-\eps}$ Carmichael numbers; unconditionally, Larsen had reached intervals of length
$x/(\log x)^{1/(2+\delta)}$ for every $\delta>0$. We also bound the least Carmichael number in a residue class by a power
of the modulus: if $m$ is large and all its prime factors exceed $(\log m)^{3.52}$, every reduced
class modulo $m$ contains a Carmichael number $n\le m^{4.64}$; a more general statement allows
small prime factors of $m$, for the classes $a\equiv1$ modulo the part of $m$ composed of them. Both
proofs rest on the equidistribution of products of primes $p$ with $p-1$
smooth, in the form given by Granville with Claude, and on Lichtman's supply of such primes; the
second uses a moment bound of Padhi.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A \emph{Carmichael number} is a composite integer $n$ such that $a^{n}\equiv a\pmod n$ for every
integer $a$ (equivalently, $a^{n-1}\equiv1\pmod n$ for every $a$ prime to $n$). Alford, Granville and Pomerance \cite{AGP} proved that there are infinitely many of
them. This paper is about two finer questions: whether short intervals contain Carmichael numbers,
and how small the least Carmichael number in a given residue class is. It gives an answer to each
under the generalised Riemann hypothesis.

Throughout, \textbf{GRH} denotes the following statement: for every Dirichlet character $\chi$
(the trivial character modulo $1$ included, so that the Riemann zeta function is included),
$L(s,\chi)\neq0$ for $\re s>1/2$.

\subsection{Short intervals}

\begin{theorem}\label{thm:A}
Assume GRH. For every $\eps>0$ there is $x_0(\eps)$ such that, for every real $x\ge x_0(\eps)$, the
interval
\[
\Bigl(x,\ x+x\exp\Bigl(-\bigl(\tfrac12-\eps\bigr)\frac{\log x}{\log\log x}\Bigr)\Bigr]
\]
contains at least $x^{1/2-\eps}$ Carmichael numbers.
\end{theorem}

The unconditional result is due to Larsen \cite[Theorem~1, p.~3 of the arXiv version]{Lar23}:
``For all $\delta>0$ and $x$ sufficiently large in terms of $\delta$, there are at least
$e^{\frac{\log x}{(\log\log x)^{2+\delta}}}$ Carmichael numbers between $x$ and
$x+\frac{x}{(\log x)^{\frac{1}{2+\delta}}}$.'' It answered a question of Alford, Granville and
Pomerance, who wrote \cite[p.~708]{AGP}: ``It seems to be difficult to prove a `Bertrand's postulate
for Carmichael numbers,' that is, that there is always a Carmichael number between $x$ and $2x$
once $x$ is sufficiently large.'' In Theorem~\ref{thm:A} the length of the interval is
$x^{1-(\frac12-\eps)/\log\log x}$ in place of $x/(\log x)^{1/(2+\delta)}$, at the price of GRH. The
Carmichael numbers produced have all their prime factors below $(\log x)^{2+o(1)}$;
Remark~\ref{rem:limit} says where the constant $\frac12$ comes from. We know of no earlier result
on Carmichael numbers in intervals shorter than Larsen's, with or without a hypothesis.

\subsection{Residue classes}

It is known which classes $a \bmod m$ contain Carmichael numbers. Banks and Pomerance
\cite[Theorem~1]{BP} proved that every class with $\gcd(a,m)=1$ contains infinitely many, assuming
that the least prime in every reduced residue class modulo $d$ is $\ll d^{1+\xi/\log\log d}$, for
a certain $\xi>0$; they recall that the generalised Riemann hypothesis gives the bound
$d^{2+\eps}$ (Chowla), and they note that their hypothesis is stronger than Chowla's conjecture
$d^{1+\eps}$ \cite[p.~314]{BP}. They also observe \cite[p.~314]{BP} that a class containing a
Carmichael number must have $\gcd(g,2\varphi(g))=1$ for $g=\gcd(a,m)$. Matom\"aki
\cite[Theorem~1]{Mat} proved unconditionally that if $\gcd(a,m)=1$ and $a$ is a quadratic residue
modulo $m$, then the class contains at least $x^{1/5}$ Carmichael numbers up to $x$ ``when $x$ is
large enough (depending on $m$)''. Wright \cite[Main Theorem]{W13} proved, again unconditionally,
that every class with $\gcd(a,m)=1$ contains infinitely many Carmichael numbers; his lower bound
for their number up to $x$ is of the shape $x^{K/(\log\log\log x)^{2}}$, and he adds that the
constant $K$ ``is explicitly computable (although it depends on $M$)'' \cite[p.~2]{W13}, $M$ being
his modulus. Pomerance \cite[Theorem~1]{Pom} improved the count in every coprime class to
$x^{1/(6\log\log\log x)}$, for $x$ sufficiently large depending on $m$. Finally Larsen
\cite{Lar} calls a class $r \bmod m$ ``Carmichael compatible'' if it avoids three explicit
obstructions \cite[p.~5]{Lar}, shows that only such classes can contain Carmichael numbers
\cite[Section~9]{Lar}, and proves \cite[Theorem~1]{Lar} that each of them contains more than
$x^{1/168-\epsilon}$ Carmichael numbers below $x$, ``for every $x$ sufficiently large in terms of
$\epsilon$''.

None of these statements bounds the least Carmichael number in the class in terms of $m$: in each
of them $m$ is fixed and the count holds for large $x$, with no stated dependence on $m$. The proof
in \cite{Lar} uses the Siegel--Walfisz theorem and an exceptional modulus
\cite[Lemmas~5 and~6]{Lar}, and the paper notes that ``the previous two lemmas are ineffective
when it comes to giving a specific lower bound for $x$ in terms of $A$'' \cite[p.~13]{Lar}. For
the class $0 \bmod m$, Padhi \cite{Pad} writes that Wagstaff asked how large the least Carmichael
number $c(m)$ divisible by $m$ can be, and that ``Larsen's argument does not give an explicit
bound'' \cite[p.~1]{Pad}; taking GRH as a theorem, he proves that $c(m)\le m^{3+\eps}$ for every odd squarefree $m$
prime to $\varphi(m)$ that is large in terms of $\eps$ \cite[Theorem~1]{Pad}; his proof also uses
the unrefereed preprint \cite{OAI}. Here we treat reduced classes.

For a real number $\theta\in(0,1)$ we consider the following statement on the supply of primes $p$
with $p-1$ free of large prime factors. Here and below $p$ denotes a prime, $\Pp(j)$ denotes the
largest prime factor of an integer $j\ge2$, and $\Pp(1)=1$.
\[
S(\theta):\quad \#\{p:\ X/3<p\le X,\ \Pp(p-1)\le X^{\theta}\}\ \ge\ X^{1-o(1)}
\quad(X\to\infty).
\]
(This differs from the condition $S(1,1,1;\theta)$ of \cite[Definition~1.5]{M1}, which counts the
primes in $(\sqrt X,X]$; $S(\theta)$ implies it.) Put
\[
\tz=\frac{15}{32\sqrt{\ee}}=0.28431\ldots,\qquad \frac1{\tz}=3.5172\ldots,\qquad
\frac{2}{1-2\tz}=4.6363\ldots .
\]
By a theorem of Lichtman \cite[Theorem~1.1]{Lic} (a preprint), $S(\theta)$ holds for every $\theta>\tz$
(Lemma~\ref{lem:supply}).

\begin{theorem}\label{thm:B}
Assume GRH. Let $0<\theta<\frac12$ be such that $S(\theta)$ holds, let $2<\tau<1/\theta$, and let
$\eps>0$. There is $m_0$, depending only on $\theta$, $\tau$, $\eps$ and on the rate of convergence
in $S(\theta)$, with the following property. Let $m\ge m_0$ be an integer, let $m_1$ be the largest
divisor of $m$ all of whose prime factors are at most $(\log m)^{\tau}$, and let $a$ be an integer
with
\[
\gcd(a,m)=1\qquad\text{and}\qquad a\equiv1\pmod{m_1}.
\]
Then there is a Carmichael number $n$ with
\[
n\equiv a\pmod m\qquad\text{and}\qquad n\le m^{\frac{2\tau}{\tau-2}+\eps}.
\]
\end{theorem}

\begin{corollary}\label{cor:B1}
Assume GRH. Let $2<\tau<1/\tz$ and $\eps>0$. For every integer $m\ge m_0(\tau,\eps)$ and every $a$
prime to $m$ with $a\equiv1$ modulo the largest divisor of $m$ composed of primes
$\le(\log m)^{\tau}$, the least Carmichael number $n\equiv a\pmod m$ satisfies
$n\le m^{2\tau/(\tau-2)+\eps}$. In particular there is $m_0$ such that, if $m\ge m_0$ and every
prime factor of $m$ exceeds $(\log m)^{3.52}$ (for instance if $m$ is prime), then every class
$a \bmod m$ with $\gcd(a,m)=1$ contains a Carmichael number $n\le m^{4.64}$.
\end{corollary}

\begin{corollary}\label{cor:B2}
Assume GRH, and assume that $S(\theta)$ holds for every $\theta>0$. Then for every $\eps>0$ there are
$\tau=\tau(\eps)>2$ and $m_0(\eps)$ such that for every integer $m\ge m_0(\eps)$ and every $a$ prime
to $m$ with $a\equiv1$ modulo the largest divisor of $m$ composed of primes $\le(\log m)^{\tau}$,
the least Carmichael number $n\equiv a\pmod m$ satisfies $n\le m^{2+\eps}$.
\end{corollary}

The hypothesis of Corollary~\ref{cor:B2} is asserted, unconditionally, in an unrefereed preprint
of OpenAI
\cite[Theorem~1.2]{OAI}: ``For every fixed $0<\delta<1/4$, as $x\to\infty$,
$\#\{p: p \text{ prime},\ 2x<p\le5x,\ \Pp(p-1)\le x^{\delta}\}\ge x^{1-o(1)}$'' (with $X=5x$ this
gives $S(\delta)$, and $S(\theta)$ follows for every $\theta\ge\delta$). Under GRH the same
statement for primes in $(2x,5x]$ is asserted by Padhi, also in an unrefereed preprint: it is the
case of the empty set in \cite[Theorem~2]{Pad}, which is described at the end of
Section~\ref{ss:method} (see also \cite[Remark~6.6]{M1}). The weaker statement $S(1,1,1;\theta)$
of \cite{M1}, for every $\theta>0$, can also be deduced from Theorem~3 of Hughes \cite{Hug}, by an
argument outlined in \cite[Remark~6.6]{M1} and not written out there; we have not checked that it
gives $S(\theta)$, which counts the primes in $(X/3,X]$. None of \cite{OAI}, \cite{Pad} and
\cite{Hug} is refereed. We use $S(\theta)$ for every $\theta>0$ only as a hypothesis.
Remark~\ref{rem:two} says where the exponent $2$ comes from.

The condition $a\equiv1\pmod{m_1}$ is a restriction of the method and not of the problem: by the
theorems of Wright and Larsen quoted above, every reduced class contains Carmichael numbers.
Remark~\ref{rem:notcovered} explains what happens in the classes that we do not cover.

\subsection{Method and credits}\label{ss:method}

Both theorems are proved by the same mechanism. One takes the primes $p\le X$ with $p-1$ free of
prime factors above $X^{\theta}$, for a suitable scale $X$ and some $\theta<\frac12$; the least
common multiple $L$ of the numbers $p-1$ satisfies $\log L\le X^{\theta}\log X$, and a product $n$
of distinct such primes with $n\equiv1\pmod L$ is a Carmichael number (Lemma~\ref{lem:korselt}). The
problem is to show that the products of these primes are equidistributed modulo $L$, together with
whatever else is prescribed: the size of $n$ in Theorem~\ref{thm:A}, the class of $n$ modulo $m$ in
Theorem~\ref{thm:B}.

\emph{The counting argument.} The equidistribution is obtained as in the paper of Granville with
Claude \cite[Section~2]{GC}, who prove that the number of Carmichael numbers up to $x$ is
$x^{1-o(1)}$, taking GRH as a theorem and an asymptotic count of the primes $p$ with $p-1$ smooth
from an unrefereed OpenAI preprint \cite{OAI2}; they in turn rework the formal proof of
that statement by Kohlmeyer, Kruer, Howe and Huffman \cite{KKHH}, and use ideas of Larsen
\cite{Lar23}. The two devices of \cite{GC} are a bound for the number of characters that are biased on the chosen
primes \cite[(2.2)]{GC}, and a short list of auxiliary primes, chosen among all primes of size $X$
and adjoined to the construction, which removes those characters \cite[(2.3)]{GC}; we call them
\emph{correction primes}, a term used by Shunia \cite{Shu}. Under GRH the remaining characters contribute a negligible amount. In
\cite{M1} this argument was carried out for an arbitrary residue class modulo $L$ (for Carmichael
numbers, a count of products of primes in a prescribed class modulo a large modulus under GRH had
been given by Padhi \cite[Section~8]{Pad}; see \cite[Section~1.3]{M1}), with a bound for
character sums over primes that is linear in the logarithm of the conductor, so that every exponent
$\theta<\frac12$ can be used. Sections~\ref{sec:grh} and~\ref{sec:engine} of the present paper prove
analogues of the three lemmas that carry this argument in \cite{M1}, with the character $\chi(n)$
replaced by $\chi(n)n^{i\omega}$ for real $\omega$. Lemma~\ref{lem:grh} is \cite[Lemma~3.1]{M1}
with this twist. Lemmas~\ref{lem:few} and~\ref{lem:corr} are proved as
\cite[Lemmas~4.1 and~4.2]{M1} are, but for primes in $(X/3,X]$ with no restriction to residue
classes, with the twist, and, in Lemma~\ref{lem:corr}, with a set $\cQ_0$ of excluded correction
primes; their constants differ from those of \cite{M1}. The paper is self-contained: these lemmas
are proved in full, and Theorem~\ref{thm:B} uses the case $\omega=0$.
The credit for the counting argument belongs to \cite{GC} and \cite{KKHH}.

\emph{Short intervals.} To place $n$ in an interval $(x,x\ee^{h})$ one applies Fourier analysis on
$(\Z/L\Z)^{\times}\times\R$ to the pair ($n$ modulo $L$, $\log n$). This is what Larsen does
unconditionally in \cite[Section~4]{Lar23}: his Theorem~4 counts the divisors $d$ of a product of
primes with $d\equiv1$ modulo a given integer and $\log d$ in a prescribed short interval, under a
condition on the spread of the numbers $\omega\log q_i$ \cite[(4)]{Lar23}, to which our
Lemma~\ref{lem:spread} corresponds. The twisted lemmas show that every pair $(\chi,\omega)$ is
harmless, except $\chi$ trivial and $|\omega|<40$; that range is governed by the distribution of
the sizes of the primes themselves and is treated by the Brun--Titchmarsh inequality and a local
limit theorem. What limits the length of the interval in this proof is the error term of
Lemma~\ref{lem:grh}: a frequency $\omega$ of size $1/h$ costs a factor $\log(1/h)$, which forces
$X\ge(\log x)^{2-o(1)}$ (Remark~\ref{rem:limit}).

\emph{Residue classes.} For Theorem~\ref{thm:B} random subsets are too wasteful: in the argument
above they have about $\log m$ elements of size $(\log m)^{2+o(1)}$, which would give only a bound
of the shape $m^{O(\log\log m)}$ (we do not prove this). Instead we count $s$-tuples of primes whose
product lies in the prescribed class modulo $Q=\lcm(m,L')$, where $L'$ is the least common multiple
of the numbers $p-1$ for the chosen primes $p$ and correction primes, with $s$ a constant times
$\log Q/\log X$. The tool is
due to Padhi \cite[Section~8]{Pad}: if $X^{r}<Q$, the $2r$-th moment over all characters modulo $Q$
of a sum over primes up to $X$ is bounded by counting, because two products of $r$ such primes
that are congruent modulo $Q$ are equal \cite[Lemma~8.3]{Pad}; the characters are then split
according to the size of their sums \cite[Lemmas~8.1 and~8.7]{Pad}, and the number of $s$-tuples
with a given product, and of those with a repeated entry, is read off
\cite[proof of Theorem~1]{Pad}. These three steps are Padhi's; since
\cite{Pad} is an unrefereed preprint, we reproduce their short proofs (Lemma~\ref{lem:moment} and
the proof of Proposition~\ref{prop:tuples}). What is new here is the application to a reduced
residue class modulo $m$ (the modulus $\lcm(m,L')$ and the role of the smooth part $m_1$); the
treatment of the characters with large sums by the correction primes of \cite{GC}, in place of the
group of exceptional characters and the auxiliary primes of \cite[Proposition~8.6]{Pad}; and the
dependence of the exponent on the supply, $2\tau/(\tau-2)$ with $\tau<1/\theta$, which allows a
supply at a fixed exponent such as Lichtman's. Padhi also proves \cite[Theorem~2]{Pad}, using GRH
and by modifying the construction of \cite{OAI}, a supply of primes $p$ with $p-1$ smooth and
divisible by no prime of a given set: for fixed $0<\delta<\frac14$ there are at least $x^{1-o(1)}$
primes $p\in(2x,5x]$ with $\Pp(p-1)\le x^{\delta}$ and $\ell\nmid p-1$ for every $\ell\in E$,
uniformly over the sets $E$ of odd primes that are $Z_0$-sparse in the sense of
\cite[Definition~1.1]{Pad}, for each fixed $Z_0$. He shows that, for an absolute $Z_0$, the set of
prime factors of every odd squarefree integer $n$ prime to $\varphi(n)$ is $Z_0$-sparse
\cite[Lemma~2.1]{Pad}. When the set of prime factors of $m$ is $Z_0$-sparse and is taken as $E$,
these primes have $\gcd(p-1,m)=1$, and the restriction discussed in Remark~\ref{rem:notcovered}
does not arise for them. We have not examined whether his argument, so modified, extends to reduced
classes.

\subsection{The hypothesis}

Theorems~\ref{thm:A} and~\ref{thm:B} and their corollaries have GRH as an explicit hypothesis.
Proofs of GRH for Dirichlet $L$-functions formalised in the Lean proof assistant were announced in
November 2026 by Alp\"oge \cite{Alp} and in December 2026 by OpenAI (see \cite[ref.~17]{Shu}); the
first is reported to have been machine-checked by the Lean FRO and the Mathlib Initiative and by
Sutherland (see the references in \cite{Pad}). Further, \cite{GC}, \cite{Pad} and \cite{Shu} treat
GRH for Dirichlet $L$-functions as a theorem. These proofs have not been refereed. GRH is used in
this paper only through Lemma~\ref{lem:grh}. Section~\ref{sec:formal} describes the formal
versions of the statements of this paper and what their formal proofs rest on.

\subsection{Conventions}

The letters $p$ and $q$ always denote primes; $q$ is reserved for correction primes. We write
$\varphi$ for Euler's
function, $\pi(t)$ for the number of primes up to $t$, $\log$ for the natural logarithm, and
$\|t\|$ for the distance from the real number $t$ to the nearest integer. The statement
$F(X)\ge X^{1-o(1)}$ means $\liminf\log F(X)/\log X\ge1$. Constants called absolute do not depend on
any parameter. The order in which the parameters of the two proofs are chosen is stated in
Sections~\ref{ss:paramA} and~\ref{ss:paramB}.

Only the following elementary half of Korselt's criterion is used in the proofs (the criterion,
with both directions, is stated in \cite[p.~703]{AGP}).

\begin{lemma}\label{lem:korselt}
Let $n$ be a squarefree composite integer such that $p-1$ divides $n-1$ for every prime $p$ dividing
$n$. Then $n$ is a Carmichael number.
\end{lemma}

\begin{proof}
Let $a$ be an integer and $p$ a prime factor of $n$. If $p\mid a$, then $a^{n}\equiv a\pmod p$. If
not, $a^{p-1}\equiv1\pmod p$, hence $a^{n-1}\equiv1$ and $a^{n}\equiv a\pmod p$. Since $n$ is
squarefree, $a^{n}\equiv a\pmod n$.
\end{proof}

\begin{lemma}\label{lem:supply}
$S(\theta)$ holds for every $\theta>\tz$. More precisely, there are an absolute constant
$A_0\ge1$ and $X_1$ such that for $X\ge X_1$
\begin{equation}\label{eq:lichtman}
\#\{p:\ X/2<p\le X,\ \Pp(p-1)\le X^{0.29}\}\ \ge\ \frac{X}{(\log X)^{A_0}} .
\end{equation}
\end{lemma}

\begin{proof}
Lichtman's theorem \cite[Theorem~1.1]{Lic} reads: ``For fixed nonzero $a\in\Z$ and
$\beta>15/32\sqrt{e}=0.2843\cdots$, there exists $C\ge1$ such that
\[
\sum_{\substack{x<p\le2x\\ \Pp(p-a)\le x^{\beta}}}1\ \gg\ \frac{x}{(\log x)^{C}}\,.\text{''}
\]
Apply this with $a=1$ and $x=X/2$. For $\beta=\theta$ it gives $S(\theta)$, because
$(X/2)^{\theta}\le X^{\theta}$. For $\beta=0.29$ it gives \eqref{eq:lichtman} with $A_0=C+1$.
\end{proof}

\section{Sums over primes under GRH}\label{sec:grh}

\begin{lemma}[A form of the Borel--Carath\'eodory inequality]\label{lem:BC}
Let $R>0$ and $A>0$, and let $F$ be analytic in the disc $|z-z_0|<R$ with $F(z_0)=0$ and
$\re F(z)\le A$ in the disc. Then
\[
|F'(z)|\le\frac{8AR}{(R-|z-z_0|)^{2}}\qquad(|z-z_0|<R).
\]
\end{lemma}

\begin{proof}
We may take $z_0=0$. The function $G=F/(2A-F)$ is analytic in the disc, because
$\re(2A-F)\ge A>0$; it satisfies $G(0)=0$ and $|G|\le1$, because $|F|\le|2A-F|$ is equivalent to
$\re F\le A$. By Schwarz's lemma $|G(w)|\le|w|/R$, and $F=2AG/(1+G)$ gives
\[
|F(w)|\le\frac{2A|G(w)|}{1-|G(w)|}\le\frac{2A|w|}{R-|w|}\qquad(|w|<R).
\]
Let $|z|=r<R$. For $|w-z|=(R-r)/2$ we have $|w|\le(R+r)/2$, so $|F(w)|\le4AR/(R-r)$, and Cauchy's
estimate on this circle gives $|F'(z)|\le8AR/(R-r)^{2}$.
\end{proof}

For a smooth function $u$ with compact support in $(0,\infty)$ put
$\hat u(s)=\int_0^{\infty}u(v)v^{s-1}\,dv$. This is an entire function, and three integrations by
parts give a constant $C_u'$ with
\begin{equation}\label{eq:mellindecay}
|\hat u(s)|\le C_u'(1+|s|)^{-3}\qquad(\tfrac12\le\re s\le2).
\end{equation}

\begin{lemma}\label{lem:grh}
Assume GRH. Let $u$ be a smooth function with compact support in $(0,\infty)$. There is a constant
$C_u$ such that for every Dirichlet character $\chi$ modulo $d\ge1$, every real $\Delta$ and every
$Y\ge\ee^{4}$,
\begin{multline*}
\Bigl|\ \sum_{p}u(p/Y)(\log p)\chi(p)p^{i\Delta}\ -\ \delta_\chi\,\hat u(1+i\Delta)\,Y^{1+i\Delta}\ \Bigr|\\
\le\ C_u\,\sqrt{Y}\,(\log Y)^{2}\,\log\bigl(3d(1+|\Delta|)\bigr),
\end{multline*}
where $\delta_\chi=1$ if $\chi$ is principal and $\delta_\chi=0$ otherwise.
\end{lemma}

For $\Delta=0$ this is \cite[Lemma~3.1]{M1}. The point of the lemma is that the right-hand side is
linear in $\log d$ and in $\log(1+|\Delta|)$.

\begin{proof}
\emph{Step 1: logarithmic derivatives.} Let $\chi$ be a non-principal character modulo $d$, let
$t$ be real, $z_0=2+it$ and $R=\frac32$. Partial summation and $|\sum_{j\le v}\chi(j)|\le d$ give
$L(z,\chi)=z\int_1^{\infty}\bigl(\sum_{j\le v}\chi(j)\bigr)v^{-z-1}\,dv$ and hence
$|L(z,\chi)|\le d|z|/\re z$ for $\re z>0$. By GRH, $L(z,\chi)\ne0$ for $\re z>\frac12$ (if $\chi$ is
induced by a primitive character $\chi^{*}$, the two $L$-functions differ by finitely many factors
$1-\chi^{*}(p)p^{-z}$, which vanish only on $\re z=0$). So
$F(z)=\log L(z,\chi)-\log L(z_0,\chi)$ is analytic in the disc $|z-z_0|<\frac32$. There
$|z|\le\frac72+|t|$ and $\re z>\frac12$, and $|L(z_0,\chi)|^{-1}\le\zeta(2)$ (because
$1/L(z_0,\chi)=\sum_{n\ge1}\mu(n)\chi(n)n^{-z_0}$ and $\re z_0=2$), so
\[
\re F(z)\le\log\bigl(2d(\tfrac72+|t|)\bigr)+\log\zeta(2)\le3\log\bigl(d(3+|t|)\bigr).
\]
For $s=\sigma+it$ with $\frac12+\frac1{\log Y}\le\sigma\le2$ we have
$R-|s-z_0|=\sigma-\frac12\ge1/\log Y$, and Lemma~\ref{lem:BC} gives
\begin{equation}\label{eq:logder}
\Bigl|\frac{L'}{L}(\sigma+it,\chi)\Bigr|\le36\,(\log Y)^{2}\log\bigl(d(3+|t|)\bigr)
\qquad\bigl(\tfrac12+\tfrac1{\log Y}\le\sigma\le2\bigr).
\end{equation}
For the zeta function put $g(z)=(z-1)\zeta(z)$, an entire function with $g(1)=1$ and, by GRH,
without zeros in $\re z>\frac12$. From $\zeta(z)=\frac{z}{z-1}-z\int_1^{\infty}\{v\}v^{-z-1}\,dv$
for $\re z>0$ we get $|g(z)|\le|z|+|z||z-1|/\re z\le4(3+|t|)^{2}$ in the disc, and
$|g(z_0)|\ge|\zeta(2+it)|\ge\zeta(2)^{-1}$ (for the same reason). The same argument, with $F=\log g-\log g(z_0)$ and
$\re F\le4\log(3+|t|)$, gives
\begin{equation}\label{eq:logderzeta}
\Bigl|\frac{\zeta'}{\zeta}(\sigma+it)+\frac{1}{\sigma+it-1}\Bigr|\le48\,(\log Y)^{2}\log(3+|t|)
\qquad\bigl(\tfrac12+\tfrac1{\log Y}\le\sigma\le2\bigr).
\end{equation}
If $\chi_0$ is the principal character modulo $d$, then
$\frac{L'}{L}(s,\chi_0)=\frac{\zeta'}{\zeta}(s)+\sum_{p\mid d}\frac{\log p}{p^{s}-1}$, and the sum is
at most $\sum_{p\mid d}\frac{\log p}{\sqrt p-1}\le\frac52\log d$ in absolute value for
$\re s\ge\frac12$.

\emph{Step 2: the contour.} Let $\Lambda$ be the von Mangoldt function. By Mellin inversion,
\[
\sum_{j\ge1}\Lambda(j)\chi(j)j^{i\Delta}u(j/Y)
=\frac{1}{2\pi i}\int_{\re s=2}-\frac{L'}{L}(s-i\Delta,\chi)\,\hat u(s)\,Y^{s}\,ds .
\]
We move the line of integration to $\re s=\sigma_1:=\frac12+\frac1{\log Y}\le\frac34$. By
\eqref{eq:mellindecay}, \eqref{eq:logder} and \eqref{eq:logderzeta} the integrand tends to $0$ on
horizontal segments. On the new line $s=\sigma_1+it$, the point $s-i\Delta$ has imaginary part
$t-\Delta$, and $3+|t-\Delta|\le(3+|t|)(1+|\Delta|)$. If $\chi$ is non-principal there is no pole,
and since $Y^{\sigma_1}=\ee\sqrt Y$, \eqref{eq:mellindecay} and \eqref{eq:logder} bound the new
integral by
\begin{multline*}
\ee\sqrt Y\cdot36(\log Y)^{2}\,C_u'\int_{-\infty}^{\infty}
\frac{\log\bigl(d(1+|\Delta|)\bigr)+\log(3+|t|)}{(1+|t|)^{3}}\,dt\\
\ll_u\ \sqrt Y(\log Y)^{2}\log\bigl(3d(1+|\Delta|)\bigr).
\end{multline*}
If $\chi=\chi_0$ is principal, $-\frac{L'}{L}(s-i\Delta,\chi_0)$ has a simple pole at $s=1+i\Delta$
with residue $1$, which contributes $\hat u(1+i\Delta)Y^{1+i\Delta}$; on the new line
$|s-i\Delta-1|\ge\frac14$, so that by \eqref{eq:logderzeta}
\[
\Bigl|\frac{L'}{L}(s-i\Delta,\chi_0)\Bigr|\le4+48(\log Y)^{2}\log\bigl((3+|t|)(1+|\Delta|)\bigr)+\tfrac52\log d ,
\]
and the integral is bounded as before.

\emph{Step 3: prime powers.} The terms $j=p^{e}$ with $e\ge2$ contribute at most
$\|u\|_\infty\sum_{p^{e}\le c_uY,\ e\ge2}\log p\ll_u\sqrt Y$, where the support of $u$ is contained
in $(0,c_u]$.
\end{proof}

We fix once and for all two smooth functions $u_0,u_1:(0,\infty)\to[0,1]$ such that
\begin{align*}
u_0&=1 \text{ on } [\tfrac13,1], & \operatorname{supp}u_0&\subset[\tfrac14,2];\\
u_1&=1 \text{ on } [0.6,0.9], & \operatorname{supp}u_1&\subset[0.55,0.95],
\end{align*}
with $u_1$ non-decreasing on $[0.55,0.6]$ and non-increasing on $[0.9,0.95]$. Then
$\hat u_0(1)=\int u_0\le\frac74$ and $\hat u_1(1)=\int u_1\ge0.3$, and an integration by parts gives,
for real $\omega\neq0$,
\begin{equation}\label{eq:u1decay}
|\hat u_1(1+i\omega)|=\Bigl|\frac{1}{1+i\omega}\int u_1'(v)v^{1+i\omega}\,dv\Bigr|\le\frac{1.9}{|\omega|} .
\end{equation}
By \eqref{eq:mellindecay} there is an absolute constant $U_0$ such that
\begin{equation}\label{eq:U0}
\sum_{j}|\hat u_0(1+i\Delta_j)|\le U_0
\end{equation}
for every finite family of real numbers $\Delta_j$ with $|\Delta_j|\ge1$ and
$|\Delta_j-\Delta_{j'}|\ge1$ for $j\ne j'$. Lemma~\ref{lem:grh} gives an absolute constant
$C_1\ge1$ and an absolute $Y_0\ge\ee^{4}$ such that, under GRH, for all $Y\ge Y_0$, all $d\ge1$,
every Dirichlet character $\chi$ modulo $d$, every real $\Delta$ and $\nu\in\{0,1\}$,
\begin{multline}\label{eq:G1}
\Bigl|\sum_pu_\nu(p/Y)(\log p)\chi(p)p^{i\Delta}-\delta_\chi\hat u_\nu(1+i\Delta)Y^{1+i\Delta}\Bigr|\\
\le C_1\sqrt Y(\log Y)^{2}\log\bigl(3d(1+|\Delta|)\bigr),
\end{multline}
and
\begin{equation}\label{eq:G2}
\sum_pu_1(p/Y)\log p\ \ge\ 0.29\,Y,\qquad\sum_pu_0(p/Y)\log p\ \le\ 2Y.
\end{equation}

\section{Exceptional cells and correction primes}\label{sec:engine}

\subsection{Setting}\label{ss:setting}

In this section $X\ge X_0$ is a real number, where $X_0\ge\max(Y_0,27)$ is a sufficiently large
absolute constant; $\cP$ is a set of $N$ primes in $(X/3,X]$; $\cQ$ is the set of all primes in
$(0.55X,0.95X)$; and $D\ge X$, $T\ge0$ and $0<\eta\le\frac13$ are real numbers. We put
\[
E=\sqrt X(\log X)^{2}\log\bigl(3D(1+T)\bigr),\qquad K=\frac{C_2X}{\eta^{2}N\log X},\qquad C_2=3(2+U_0),
\]
and we assume
\begin{equation}\label{eq:hyp}
10^{4}\,C_1\,E\ \le\ \eta^{2}N .
\end{equation}
A \emph{cell} is a pair $(\chi,\omega)$, where $\chi$ is a primitive Dirichlet character of
conductor at most $D$ (the trivial character, of conductor $1$, is allowed) and $\omega$ is a real
number with $|\omega|\le T$. The cell is \emph{exceptional} if
\[
\Bigl|\sum_{p\in\cP}\chi(p)p^{i\omega}\Bigr|\ \ge\ \eta N .
\]
For a primitive character $\chi$ of conductor at most $D$ let $\cE_\chi$ be the set of
$\omega\in[-T,T]$ such that $(\chi,\omega)$ is exceptional; it is a closed set. These notions depend
on $\cP$, $D$, $T$ and $\eta$ only.

\begin{lemma}[Few exceptional cells]\label{lem:few}
Assume GRH and \eqref{eq:hyp}. Let $(\chi_1,\omega_1),\dots,(\chi_t,\omega_t)$ be distinct
exceptional cells such that $|\omega_j-\omega_{j'}|\ge1$ whenever $j\ne j'$ and
$\chi_j=\chi_{j'}$. Then $t\le K$. Consequently:
\begin{enumerate}[label=\textup{(\alph*)}]
\item at most $K$ primitive characters $\chi$ have $\cE_\chi\ne\emptyset$, and in particular at
most $K$ have $0\in\cE_\chi$;
\item $\sum_\chi\meas(\cE_\chi)\le2K$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $\omega_j=0$ this is the argument of \cite[(2.2)]{GC}, with threshold $\eta N$ in place of
$N/3$ and with a smooth weight. Put $w(p)=u_0(p/X)\log p/\log(X/3)$, so that $w\ge0$ and
$w(p)\ge1$ for $p\in(X/3,X]$. Choose complex numbers $c_j$ of absolute value $1$ with
$c_j\sum_{p\in\cP}\chi_j(p)p^{i\omega_j}\ge\eta N$. By the Cauchy--Schwarz inequality,
\begin{align*}
(t\,\eta N)^{2}&\le\Bigl(\sum_{p\in\cP}\Bigl|\sum_jc_j\chi_j(p)p^{i\omega_j}\Bigr|\Bigr)^{2}
\le N\sum_{p}w(p)\Bigl|\sum_jc_j\chi_j(p)p^{i\omega_j}\Bigr|^{2}\\
&=N\sum_{j,j'}c_j\overline{c_{j'}}\sum_pw(p)\,\chi_j\overline{\chi_{j'}}(p)\,p^{i(\omega_j-\omega_{j'})}.
\end{align*}
We bound the inner sums by \eqref{eq:G1} and \eqref{eq:G2} with $Y=X$; note that
$\log(3D^{2}(1+2T))\le2\log(3D(1+T))$. For $j=j'$ the inner sum is at most $2X/\log(X/3)$. For
$j\ne j'$ with $\chi_j\ne\chi_{j'}$, the character $\chi_j\overline{\chi_{j'}}$ is non-principal
modulo the least common multiple of the two conductors, which is at most $D^{2}$ (two distinct
primitive characters do not induce the same character), so the inner sum is at most
$2C_1E/\log(X/3)$ in absolute value. For $j\ne j'$ with $\chi_j=\chi_{j'}$, the character
$\chi_j\overline{\chi_j}$ is principal modulo the conductor of $\chi_j$, and with
$\Delta=\omega_j-\omega_{j'}$ the inner sum is at most
$\bigl(|\hat u_0(1+i\Delta)|X+2C_1E\bigr)/\log(X/3)$ in absolute value; for fixed $j$, the numbers
$\Delta$ that occur are at least $1$ in absolute value and at distance at least $1$ from one
another, so by \eqref{eq:U0} these terms contribute at most $U_0X/\log(X/3)$ for each $j$. Hence
\[
t^{2}\eta^{2}N\log(X/3)\le t\,(2+U_0)X+2t^{2}C_1E .
\]
By \eqref{eq:hyp}, $2C_1E\le\eta^{2}N\log(X/3)/2$, so
$t\le2(2+U_0)X/(\eta^{2}N\log(X/3))\le K$.

(a) follows by taking one cell for each character. (b) For each $\chi$ let $\Omega_\chi$ be a
maximal subset of $\cE_\chi$ whose elements are at distance at least $1$ from one another. The
cells $(\chi,\omega)$ with $\omega\in\Omega_\chi$ form a family as above, so
$\sum_\chi|\Omega_\chi|\le K$, and $\cE_\chi$ is covered by the intervals $[\omega-1,\omega+1]$,
$\omega\in\Omega_\chi$.
\end{proof}

\begin{lemma}[Correction primes]\label{lem:corr}
Assume GRH and \eqref{eq:hyp}. Let $\cQ_0$ be a subset of $\cQ$ and $k\ge1$ an integer with
$12\,k\,(k+|\cQ_0|)\log X\le X$. Put $\cE'_\chi=\cE_\chi$ if $\chi$ is non-trivial, and
$\cE'_\chi=\{\omega\in\cE_\chi:|\omega|\ge40\}$ if $\chi$ is trivial. Then there are distinct primes
$q_1,\dots,q_k\in\cQ\setminus\cQ_0$ such that
\begin{equation}\label{eq:corr}
\sum_{\substack{\chi\ \mathrm{non\text{-}trivial}\\ 0\in\cE_\chi}}\ \prod_{j=1}^{k}\Bigl|\frac{1+\chi(q_j)}{2}\Bigr|
\ +\ \sum_{\chi}\int_{\cE'_\chi}\prod_{j=1}^{k}\Bigl|\frac{1+\chi(q_j)q_j^{i\omega}}{2}\Bigr|\,d\omega
\ \le\ \tfrac92\,K\,(0.77)^{k},
\end{equation}
the sums being over primitive characters of conductor at most $D$.
\end{lemma}

\begin{proof}
For the first sum this is \cite[(2.3)]{GC}, with a smooth weight. Put $w_1(q)=u_1(q/X)\log q$ and
$W=\sum_{q\in\cQ}w_1(q)$; by \eqref{eq:G2}, $W\ge0.29X$. Let $(\chi,\omega)$ be a cell. If $\chi$
is non-trivial, it is a non-principal character modulo its conductor, which is at most $D$, and by
\eqref{eq:G1}, \eqref{eq:hyp} and $N\le X$,
\[
\Bigl|\sum_{q\in\cQ}w_1(q)\chi(q)q^{i\omega}\Bigr|\le C_1E\le10^{-4}X .
\]
If $\chi$ is trivial and $|\omega|\ge40$, then by \eqref{eq:G1} and \eqref{eq:u1decay},
\[
\Bigl|\sum_{q\in\cQ}w_1(q)q^{i\omega}\Bigr|\le\frac{1.9}{40}X+C_1E\le0.048\,X .
\]
Choose $q_1,\dots,q_k$ independently at random in $\cQ$, each with the law $\Prob[q]=w_1(q)/W$. For
$|z|\le1$ we have $|\frac{1+z}{2}|^{2}\le\frac12(1+\re z)$. So, in both cases above,
\[
\Ex\Bigl|\frac{1+\chi(q_j)q_j^{i\omega}}{2}\Bigr|^{2}\le\frac12+\frac12\cdot\frac{0.048\,X}{W}\le0.583 ,
\]
and by independence and the Cauchy--Schwarz inequality
$\Ex\prod_j|\frac{1+\chi(q_j)q_j^{i\omega}}{2}|\le(0.583)^{k/2}\le(0.77)^{k}$. By
Lemma~\ref{lem:few} and Fubini's theorem, the expectation of the left-hand side of \eqref{eq:corr}
is at most $(K+2K)(0.77)^{k}$. The probability that two of the $q_j$ are equal, or that some $q_j$
lies in $\cQ_0$, is at most
\[
\Bigl(\binom k2+k|\cQ_0|\Bigr)\max_q\Prob[q]\ \le\ k(k+|\cQ_0|)\,\frac{\log X}{0.29\,X}\ \le\ \frac13 .
\]
Since the left-hand side of \eqref{eq:corr} is non-negative, its mean over the tuples with distinct
entries outside $\cQ_0$ is at most $\frac32\cdot3K(0.77)^{k}$, and some such tuple does not exceed
the mean.
\end{proof}

\section{Carmichael numbers in short intervals}\label{sec:intervals}

In this section we prove Theorem~\ref{thm:A}. Three lemmas come first: a weight function, a
statement on the spread of the logarithms of primes, and a local limit theorem. The parameters of
the proof are then fixed in the order stated in Section~\ref{ss:paramA}.

\subsection{A weight with a small Fourier transform}

\begin{lemma}\label{lem:weight}
Let $0<h\le1$. There are a continuous function $\Psi_h:\R\to[0,1]$, vanishing outside the open
interval $(0,h)$, and a continuous even function $\Phi_h:\R\to\R$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int_{\R}\Psi_h(v)\ee^{-i\omega v}\,dv=\ee^{-i\omega h/2}\,\Phi_h(\omega)$ for all real $\omega$;
\item $|\Phi_h(\omega)|\le h/2$ and $\Phi_h(\omega)\ge\frac h2\bigl(1-\omega^{2}h^{2}/8\bigr)$;
\item $|\Phi_h(\omega)|\le\frac h2\,\ee^{4}J\ee^{-2J}$ whenever $J:=\bigl(3h|\omega|/(2\pi^{2})\bigr)^{1/2}\ge1$;
\item if $T>0$ and $J_T:=\bigl(3hT/(2\pi^{2})\bigr)^{1/2}\ge1$, then
$\int_{|\omega|>T}|\Phi_h(\omega)|\,d\omega\le10^{3}(J_T+1)^{2}\ee^{-2J_T}$;
\item $\Psi_h(v)=\frac1{2\pi}\int_{\R}\Phi_h(\omega)\ee^{i\omega(v-h/2)}\,d\omega$ for all real $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $a_j=3h/(\pi^{2}j^{2})$ for $j\ge1$, so that $\sum_ja_j=h/2$. Let $\xi_1,\xi_2,\dots$ be
independent random variables, $\xi_j$ uniform on $[-a_j/2,a_j/2]$, and $Z=\sum_j\xi_j$; then
$|Z|\le h/4$, and $Z$ has a bounded density because $\xi_1$ has one. Put
\[
\Psi_h(v)=\Prob\bigl[\,|v-\tfrac h2-Z|\le\tfrac h4\,\bigr],\qquad
\Phi_h(\omega)=\frac{2\sin(\omega h/4)}{\omega}\prod_{j\ge1}\frac{\sin(\omega a_j/2)}{\omega a_j/2}
\]
(with the value $h/2$ at $\omega=0$). Then $0\le\Psi_h\le1$, $\Psi_h$ is continuous, and
$\Psi_h(v)=0$ unless $0<v<h$ (for $v=0$ and $v=h$ because $Z$ has no atoms). Since
$\Ex\,\ee^{-i\omega\xi_j}=\sin(\omega a_j/2)/(\omega a_j/2)$, Fubini's theorem gives (a):
\[
\int\Psi_h(v)\ee^{-i\omega v}\,dv=\Ex\int_{|v-h/2-Z|\le h/4}\ee^{-i\omega v}\,dv
=\ee^{-i\omega h/2}\,\frac{2\sin(\omega h/4)}{\omega}\,\Ex\,\ee^{-i\omega Z}.
\]
(b) The first bound is clear. By (a), $\Phi_h(\omega)=\int\Psi_h(v+\frac h2)\cos(\omega v)\,dv$, the
function $\Psi_h(\cdot+\frac h2)$ is even, non-negative, of integral $h/2$ and supported in
$[-\frac h2,\frac h2]$, and $\cos t\ge1-t^{2}/2$. (c) We have $|\sin t/t|\le\min(1,1/|t|)$ and
$|\omega|a_j/2=J^{2}/j^{2}$. Let $j_0=\lfloor J\rfloor\ge1$. Then
\[
|\Phi_h(\omega)|\le\frac h2\prod_{j\le j_0}\frac{j^{2}}{J^{2}}=\frac h2\Bigl(\frac{j_0!}{J^{j_0}}\Bigr)^{2},
\qquad \frac{j_0!}{J^{j_0}}\le\ee\sqrt{j_0}\,\ee^{-j_0}\Bigl(\frac{j_0}{J}\Bigr)^{j_0}\le\ee^{2}\sqrt J\,\ee^{-J},
\]
by the inequality $j!\le\ee\sqrt j\,(j/\ee)^{j}$. (d) Substituting $\omega=2\pi^{2}J^{2}/(3h)$ in (c),
\[
\int_{|\omega|>T}|\Phi_h|\,d\omega\le\frac{4\pi^{2}\ee^{4}}{3}\int_{J_T}^{\infty}J^{2}\ee^{-2J}\,dJ
\le\frac{2\pi^{2}\ee^{4}}{3}(J_T+1)^{2}\ee^{-2J_T} .
\]
(e) By (b) and (c), $\Phi_h$ is integrable; $\Psi_h$ is continuous and integrable, so the Fourier
inversion formula holds at every point.
\end{proof}

\subsection{The spread of the logarithms of primes}

We use the Brun--Titchmarsh inequality for intervals in the form of Montgomery and Vaughan
\cite{MV}, with modulus $1$: for all real $y>0$ and $z>1$,
\begin{equation}\label{eq:BT}
\pi(y+z)-\pi(y)\ <\ \frac{2z}{\log z} .
\end{equation}
We take it from Yamada's preprint \cite{Yam}: it is recalled there as a theorem of Montgomery and
Vaughan \cite[p.~1]{Yam}, and it follows from the case of modulus $1$ of \cite[Theorem~2]{Yam},
which has $\log z+0.8601$ in the denominator. Any inequality of this shape with an absolute constant in place of $2$ would serve, with a
different constant in Lemma~\ref{lem:spread}.

\begin{lemma}\label{lem:spread}
Let $X\ge16$, let $\cP'$ be a set of $N'$ primes in $(X/2,X]$, and suppose that
$R':=X/(N'\log X)$ satisfies $R'\le\sqrt X/48$. Then for every real $\omega$ with
$0<|\omega|\le40$,
\[
\sum_{p\in\cP'}\Bigl\|\frac{\omega\log p}{2\pi}\Bigr\|^{2}\ \ge\ c_3\,\frac{N'\omega^{2}}{R'^{2}},
\qquad c_3=\frac{1}{2(384\pi)^{2}} .
\]
\end{lemma}

\begin{proof}
We may take $\omega>0$. By \eqref{eq:BT}, $N'\le\pi(X)-\pi(X/2)<X/\log(X/2)$, so
$R'>\log(X/2)/\log X\ge\frac34$. Put $\eta_1=\omega/(384\pi R')$; then $\eta_1\le40/(288\pi)<\frac1{20}$. As $p$ runs over
$(X/2,X]$, the number $\omega\log p/(2\pi)$ runs over an interval of length
$\omega\log2/(2\pi)<4.5$, so at most five integers $j$ are within $\eta_1$ of some point of it (we
use six). For
each of them, the primes $p\in(X/2,X]$ with $|\omega\log p/(2\pi)-j|\le\eta_1$ have $\log p$ in an
interval of length $\lambda_1=4\pi\eta_1/\omega=1/(96R')$, hence lie in a closed interval of
length at most $X(1-\ee^{-\lambda_1})\le X\lambda_1=z/2$, where $z:=X/(48R')$. This interval,
whose left end is at least $X/2>z/2$, lies in an interval $(y,y+z]$ with $y>0$; since
$z\ge\sqrt X$, \eqref{eq:BT} shows that it contains at most $2z/\log z\le4z/\log X$ primes. So at most
$24z/\log X=X/(2R'\log X)=N'/2$ primes of $\cP'$ have
$\|\omega\log p/(2\pi)\|\le\eta_1$, and the others contribute at least
$\frac{N'}2\eta_1^{2}$ to the sum.
\end{proof}

\subsection{A local limit theorem}

\begin{lemma}\label{lem:llt}
There are absolute constants $M_0\ge1$ and $C_4$ with the following property. Let $X\ge16$, let
$\cP'$ be a set of $N'$ primes in $(X/2,X]$, let $q_1,\dots,q_k$ be primes in $(X/3,X]$, and let
$0<\rho\le\frac12$ be such that $M:=\rho N'$ satisfies $M\ge\max(k,M_0)$. Put
\begin{align*}
F_0(\omega)&=\prod_{p\in\cP'}\bigl(1-\rho+\rho p^{i\omega}\bigr)\prod_{j=1}^{k}\frac{1+q_j^{i\omega}}{2},
&\mu&=\rho\sum_{p\in\cP'}\log p+\frac12\sum_{j=1}^{k}\log q_j,\\
V&=\rho(1-\rho)\sum_{p\in\cP'}\log^{2}p+\frac14\sum_{j=1}^{k}\log^{2}q_j,
&\omega_*&=\frac{1}{10\log X} .
\end{align*}
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\frac14M\log^{2}X\le V\le2M\log^{2}X$;
\item $|F_0(\omega)|\le\exp(-\omega^{2}V/4)$ for $|\omega|\le\omega_*$;
\item for every $0<h\le1$, with $\Phi_h$ as in Lemma~\ref{lem:weight},
\[
\frac{1}{2\pi}\int_{|\omega|\le\omega_*}\Phi_h(\omega)\,\ee^{-i\omega\mu}F_0(\omega)\,d\omega
\ \ge\ \frac h2\,(2\pi V)^{-1/2}\bigl(1-C_4M^{-1/8}\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $V\ge\rho(1-\rho)N'\log^{2}(X/2)\ge\frac M2\log^{2}(X/2)\ge\frac M4\log^{2}X$ for $X\ge16$, and
$V\le(\rho N'+\frac k4)\log^{2}X\le2M\log^{2}X$.

(ii) Let $0<\varrho\le\frac12$ and, for real $v$ with $|v|\le\frac12$, let
$g(v)=\log(1-\varrho+\varrho\ee^{iv})$. Then $|1-\varrho+\varrho\ee^{iv}|\ge1-\varrho|v|\ge\frac34$,
$g(0)=0$, $g'(0)=i\varrho$, $g''(0)=-\varrho(1-\varrho)$, and
\[
g'''(v)=-i\varrho(1-\varrho)\,\ee^{iv}\,\frac{1-\varrho-\varrho\ee^{iv}}{(1-\varrho+\varrho\ee^{iv})^{3}},
\qquad|g'''(v)|\le\tfrac{64}{27}\varrho .
\]
So $g(v)=i\varrho v-\frac12\varrho(1-\varrho)v^{2}+g_3(v)$ with $|g_3(v)|\le0.4\,\varrho|v|^{3}$. Apply
this with $\varrho=\rho$, $v=\omega\log p$ for $p\in\cP'$, and with $\varrho=\frac12$,
$v=\omega\log q_j$: for $|\omega|\log X\le\frac12$,
\begin{equation}\label{eq:F0}
\begin{gathered}
\ee^{-i\omega\mu}F_0(\omega)=\exp\bigl(-\tfrac12\omega^{2}V+\mathcal R(\omega)\bigr),\\
|\mathcal R(\omega)|\le0.4\bigl(M+\tfrac k2\bigr)|\omega|^{3}\log^{3}X\le0.6\,M|\omega|^{3}\log^{3}X .
\end{gathered}
\end{equation}
For $|\omega|\le\omega_*$ the last bound is at most $0.06\,M\omega^{2}\log^{2}X\le\omega^{2}V/4$, by
(i), and (ii) follows.

(iii) The integral is real, because $\Phi_h$ is real and even and
$\ee^{i\omega\mu}F_0(-\omega)$ is the complex conjugate of $\ee^{-i\omega\mu}F_0(\omega)$. Put
$\omega_1=M^{1/8}V^{-1/2}$; by (i), $\omega_1\le2M^{-3/8}/\log X\le\omega_*$ if $M_0\ge20^{8/3}$.
For $|\omega|\le\omega_1$, \eqref{eq:F0} and (i) give
$|\mathcal R(\omega)|\le0.6M\omega_1^{3}\log^{3}X\le4.8M^{-1/8}\le1$ if $M_0\ge4.8^{8}$, hence
$|\ee^{\mathcal R}-1|\le2|\mathcal R|$. We split the integral into three parts.

The part $|\omega|\le\omega_1$ with $\ee^{\mathcal R}$ replaced by $1$: since
$\Phi_h(\omega)\ge\frac h2(1-\omega_1^{2}/8)$ there (Lemma~\ref{lem:weight}(b) and $h\le1$),
\[
\frac1{2\pi}\int_{|\omega|\le\omega_1}\Phi_h(\omega)\ee^{-\omega^{2}V/2}\,d\omega
\ge\frac h2\Bigl(1-\frac{\omega_1^{2}}8\Bigr)(2\pi V)^{-1/2}\bigl(1-2\ee^{-M^{1/4}/2}\bigr),
\]
because a standard normal variable exceeds $M^{1/8}$ in absolute value with probability at most
$2\ee^{-M^{1/4}/2}$; and $\omega_1^{2}\le4M^{-3/4}$.

The error from $\ee^{\mathcal R}-1$ on $|\omega|\le\omega_1$: by \eqref{eq:F0}, $|\Phi_h|\le h/2$ and
$\int_{\R}|\omega|^{3}\ee^{-\omega^{2}V/2}\,d\omega=4/V^{2}$, it is at most
\[
\frac1{2\pi}\cdot\frac h2\cdot1.2\,M\log^{3}X\cdot\frac{4}{V^{2}}\le\frac h2\cdot\frac{12.3}{M\log X}
\le\frac h2\,(2\pi V)^{-1/2}\cdot44\,M^{-1/2},
\]
using $V\ge\frac14M\log^{2}X$ and then $(2\pi V)^{1/2}\le\sqrt{4\pi M}\log X$.

The part $\omega_1<|\omega|\le\omega_*$: by (ii) and
$\int_{b}^{\infty}\ee^{-\omega^{2}V/4}\,d\omega\le\sqrt{\pi/V}\,\ee^{-b^{2}V/4}$ it is at most
$\frac h2(\pi V)^{-1/2}\ee^{-M^{1/4}/4}$ in absolute value.

Adding the three parts gives (iii) with a suitable absolute $C_4$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:A}}{Theorem 1.1}: the parameters}\label{ss:paramA}

Let $0<\eps_0\le\frac1{10}$. We prove that for all large $x$ the interval
$(x,x\ee^{h})$, with $h$ defined below, contains at least $x^{1/2-\eps_0}$ Carmichael numbers, and
that $\ee^{h}-1\le\exp(-(\frac12-3\eps_0)\log x/\log\log x)$. This is Theorem~\ref{thm:A} with
$\eps=3\eps_0$, and the theorem for a given $\eps$ implies it for every larger $\eps$. ``Large''
means large in terms of $\eps_0$. The parameters are chosen in the
following order.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $x$ is large, $\ell=\log x$, and $X=\ell^{2}(\log\ell)^{2A_0+10}$, with $A_0$ as in
Lemma~\ref{lem:supply}. So $\log X=(2+o(1))\log\ell$.
\item $\cP$ is the set of primes $p\in(X/2,X]$ with $\Pp(p-1)\le X^{0.29}$, and $N=|\cP|$. By
\eqref{eq:lichtman}, $N\ge X/(\log X)^{A_0}$. Let $L=\lcm\{p-1:p\in\cP\}$. Every prime power
dividing $L$ is at most $X$ and is a power of a prime $\le X^{0.29}$, so
$\log L\le X^{0.29}\log X\le\ell^{0.59}$.
\item $\eta=\eps_0$, and $K=C_2X/(\eps_0^{2}N\log X)\le C_2\eps_0^{-2}(\log X)^{A_0}$ as in
Section~\ref{ss:setting}; $k=\lceil4\log(8K\ell)\rceil$, so that $k=O(\log\ell)$ and
$(0.77)^{k}\le1/(8K\ell)$; and $D=LX^{k}$, so that $\log D\le\ell^{0.6}$.
\item $h=\exp\bigl(-(1-3\eps_0)\ell/\log X\bigr)$, $J_*=\log(10^{6}D\ell/h)$ and
$T=2\pi^{2}J_*^{2}/(3h)$. So $J_*=\bigl(3hT/(2\pi^{2})\bigr)^{1/2}$, $J_*\le2\ell$, $T\ge40$, and
\begin{equation}\label{eq:logT}
\log T=(1-3\eps_0)\frac{\ell}{\log X}+O(\log\ell).
\end{equation}
\item Hypothesis \eqref{eq:hyp} holds: $\log(3D(1+T))\le\ell/\log X$ by \eqref{eq:logT}, so its
left-hand side is at most $10^{4}C_1\sqrt X\,\ell\log X$, while
$\eta^{2}N\ge\eps_0^{2}X/(\log X)^{A_0}$ and $\sqrt X=\ell(\log\ell)^{A_0+5}$. Also
$12k^{2}\log X\le X$. Lemma~\ref{lem:corr}, with $\cQ_0=\emptyset$, gives distinct primes
$q_1,\dots,q_k\in(0.55X,0.95X)$ satisfying \eqref{eq:corr}.
\item $L'=\lcm(L,q_1-1,\dots,q_k-1)\le D$, $H=(\Z/L'\Z)^{\times}$,
$\cP'=\cP\setminus\{q_1,\dots,q_k\}$ and $N'=|\cP'|\ge N-k$.
\item $\rho\in(0,\frac12]$ is defined by $\mu(\rho)=\ell+\frac h2$, where
$\mu(\rho)=\rho\sum_{p\in\cP'}\log p+\frac12\sum_j\log q_j$; and $M=\rho N'$.
\end{enumerate}
In (7), $\mu$ is continuous and increasing, $\mu(0)\le\frac k2\log X<\ell$ and
$\mu(\frac12)\ge\frac{N'}{2}\log\frac X2>\ell+1$, so $\rho$ exists. From
$M\log\frac X2\le\rho\sum_{\cP'}\log p\le M\log X$ and
$\rho\sum_{\cP'}\log p=\ell+\frac h2-\frac12\sum_j\log q_j$ we get
\begin{equation}\label{eq:Mbounds}
\frac{\ell}{\log X}-\frac k2\ \le\ M\ \le\ \frac{2\ell}{\log X},
\end{equation}
so that $M\ge\max(k,M_0)$ and $\rho=M/N'\le\eps_0/4$; moreover
$R':=X/(N'\log X)\le2(\log X)^{A_0}\le\sqrt X/48$.

\emph{Arithmetic.} Every prime $p\in\cP'\cup\{q_1,\dots,q_k\}$ is prime to $L'$: $p>X/2$ exceeds
all prime factors of $L$; and $p$ does not divide $q_j-1$, because $q_j-1<X<2p$ and $q_j-1\ne p$
(one is even and the other odd). Moreover $p-1$ divides $L'$. Hence, by Lemma~\ref{lem:korselt},
every product $n$ of at least two distinct primes of $\cP'\cup\{q_j\}$ with $n\equiv1\pmod{L'}$
is a Carmichael number.

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:A}}{Theorem 1.1}: the Fourier analysis}

Let $\mathbf B$ be a random subset of $\cP'$ containing each element independently with
probability $\rho$, let $\mathbf I$ be a random subset of $\{1,\dots,k\}$ containing each index
independently with probability $\frac12$, independent of $\mathbf B$, and
$n=n_{\mathbf B,\mathbf I}=\prod_{p\in\mathbf B}p\prod_{j\in\mathbf I}q_j$. With
$\Psi=\Psi_h$ and $\Phi=\Phi_h$ from Lemma~\ref{lem:weight}, put
\[
S=\Ex\bigl[\mathbf 1[n\equiv1 \!\!\!\pmod{L'}]\ \Psi(\log n-\ell)\bigr].
\]
By the orthogonality of the characters $\vartheta$ of $H$, by Lemma~\ref{lem:weight}(e) and by
independence,
\begin{equation}\label{eq:S}
S=\frac1{|H|}\sum_{\vartheta}\frac1{2\pi}\int_{\R}\Phi(\omega)\,\ee^{-i\omega(\ell+h/2)}\,F(\vartheta,\omega)\,d\omega,
\end{equation}
where
\[
F(\vartheta,\omega)=\Ex\bigl[\vartheta(n)n^{i\omega}\bigr]
=\prod_{p\in\cP'}\bigl(1-\rho+\rho\vartheta(p)p^{i\omega}\bigr)\,\prod_{j=1}^{k}\frac{1+\vartheta(q_j)q_j^{i\omega}}{2}
\]
and $|F|\le1$. Each $\vartheta$ is induced by a unique primitive character $\chi_\vartheta$, of
conductor dividing $L'$ and so at most $D$; the map $\vartheta\mapsto\chi_\vartheta$ is injective,
and $\vartheta(p)=\chi_\vartheta(p)$ for $p\in\cP'\cup\{q_1,\dots,q_k\}$. Put
\[
S_0=\frac1{|H|}\cdot\frac h2\cdot(2\pi V)^{-1/2},
\]
with $V$ as in Lemma~\ref{lem:llt}; by that lemma and \eqref{eq:Mbounds},
$V\le2M\log^{2}X\le4\ell\log X$, so $(2\pi V)^{1/2}\le\ell$. We split the set of pairs
$(\vartheta,\omega)$ into five regions and show that the first contributes at least
$S_0(1-C_4M^{-1/8})$ to \eqref{eq:S} and each of the others at most $S_0/10$ in absolute value.

\emph{Region 1: $\vartheta$ trivial, $|\omega|\le\omega_*=1/(10\log X)$.} Here $F(\vartheta,\omega)=F_0(\omega)$ and
$\mu=\ell+\frac h2$, so Lemma~\ref{lem:llt}(iii) gives a contribution of at least
$S_0(1-C_4M^{-1/8})$.

\emph{Region 2: $\vartheta$ trivial, $\omega_*<|\omega|<40$.} For a complex number $w$ with $|w|=1$,
$|1-\rho+\rho w|^{2}=1-2\rho(1-\rho)(1-\re w)\le\exp(-2\rho(1-\rho)(1-\re w))$, and
$1-\cos(2\pi v)\ge8\|v\|^{2}$ for real $v$. With Lemma~\ref{lem:spread} and $\rho\le\frac12$,
\begin{align*}
|F_0(\omega)|&\le\exp\Bigl(-8\rho(1-\rho)\sum_{p\in\cP'}\Bigl\|\frac{\omega\log p}{2\pi}\Bigr\|^{2}\Bigr)\\
&\le\exp\Bigl(-\frac{4c_3M\omega^{2}}{R'^{2}}\Bigr)\le\exp\Bigl(-\frac{c_3M}{25(R'\log X)^{2}}\Bigr).
\end{align*}
By \eqref{eq:Mbounds} and $R'\le2(\log X)^{A_0}$, the last exponent exceeds $\log(128\ell)$ in
absolute value. So the contribution is at most
$\frac1{|H|}\cdot\frac1{2\pi}\cdot\frac h2\cdot80\cdot\frac1{128\ell}\le S_0/10$.

\emph{Region 3: $|\omega|\le T$ and $\omega\in\cE'_{\chi_\vartheta}$}, in the notation of
Lemma~\ref{lem:corr} (so the cell $(\chi_\vartheta,\omega)$ is exceptional, and $\vartheta$ is
non-trivial or $|\omega|\ge40$). Here
$|F(\vartheta,\omega)|\le\prod_j|\frac{1+\chi_\vartheta(q_j)q_j^{i\omega}}{2}|$, and by
\eqref{eq:corr} the contribution is at most
\[
\frac1{|H|}\cdot\frac1{2\pi}\cdot\frac h2\cdot\frac92K(0.77)^{k}\le\frac1{|H|}\cdot\frac h2\cdot\frac{9}{4\pi}\cdot\frac{1}{8\ell}\le\frac{S_0}{10}.
\]

\emph{Region 4: $|\omega|\le T$, the cell $(\chi_\vartheta,\omega)$ is not exceptional, and
$\vartheta$ is non-trivial or $|\omega|\ge40$.} Then $|\sum_{p\in\cP}\chi_\vartheta(p)p^{i\omega}|<\eps_0N$, so
$\sum_{p\in\cP'}(1-\re\vartheta(p)p^{i\omega})\ge N'-\eps_0N-k$ and
\[
|F(\vartheta,\omega)|\le\exp\bigl(-\rho(1-\rho)(N'-\eps_0N-k)\bigr)\le\exp\bigl(-(1-2\eps_0)M\bigr),
\]
because $\rho\le\eps_0/4$ and $(\eps_0N+k)/N'\le\frac54\eps_0$. There are $|H|$ characters, the set
of $\omega$ has measure at most $2T$, and $|\Phi|\le h/2$; so the contribution is at most
$\frac1{2\pi}\cdot\frac h2\cdot2T\exp(-(1-2\eps_0)M)$, which is at most $S_0/10$ provided that
\begin{equation}\label{eq:row4}
(1-2\eps_0)M\ \ge\ \log(4TD\ell).
\end{equation}
By \eqref{eq:Mbounds}, \eqref{eq:logT} and $\log D\le\ell^{0.6}$, the left-hand side of
\eqref{eq:row4} exceeds the right-hand side by at least
$\eps_0\ell/\log X-O(\ell^{0.6})>0$.

\emph{Region 5: $|\omega|>T$.} Since $|F|\le1$, Lemma~\ref{lem:weight}(d) bounds the contribution by
$\frac1{2\pi}10^{3}(J_*+1)^{2}\ee^{-2J_*}$. As $\ee^{J_*}=10^{6}D\ell/h$ and
$(J_*+1)^{2}\le\ee^{J_*}$, this is at most $\frac{10^{3}}{2\pi}\cdot\frac{h}{10^{6}D\ell}\le S_0/10$,
because $|H|\le D$.

The five regions cover all pairs $(\vartheta,\omega)$: for $\vartheta$ trivial and $|\omega|<40$,
Regions 1 and 2; otherwise Region 5 if $|\omega|>T$, Region 3 if $|\omega|\le T$ and the cell is
exceptional, and Region 4 if it is not. Hence, for large $x$,
\begin{equation}\label{eq:Spos}
S\ \ge\ S_0\bigl(1-C_4M^{-1/8}-\tfrac4{10}\bigr)\ \ge\ \tfrac12S_0\ >\ 0 .
\end{equation}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:A}}{Theorem 1.1}: conclusion}

Let $\cB$ be the set of pairs $(B,I)$, $B\subseteq\cP'$, $I\subseteq\{1,\dots,k\}$,
such that $n_{B,I}\equiv1\pmod{L'}$ and $x<n_{B,I}<x\ee^{h}$. Since
$\Psi(v)\ne0$ only for $0<v<h$ and $0\le\Psi\le1$,
\[
S\le\sum_{(B,I)\in\cB}\Prob\bigl[(\mathbf B,\mathbf I)=(B,I)\bigr].
\]
For $(B,I)\in\cB$ all prime factors of $n_{B,I}$ are at most $X$ and
$n_{B,I}>x$, so $|B|>b_0:=\ell/\log X-k$, and $b_0\ge2$ for large $x$; hence $n_{B,I}$ is a Carmichael
number (by the paragraph on arithmetic in Section~\ref{ss:paramA}), and
$\Prob[(\mathbf B,\mathbf I)=(B,I)]\le\rho^{|B|}\le\rho^{b_0}$. Distinct pairs give distinct
integers, because $\cP'$ and $\{q_1,\dots,q_k\}$ are disjoint. Therefore the number of Carmichael numbers in $(x,x\ee^{h})$ is at least
$|\cB|\ge S\rho^{-b_0}$. By \eqref{eq:Spos}, $|H|\le D$ and $(2\pi V)^{1/2}\le\ell$,
\[
S\ge\frac{h}{4D\ell}\ge\exp\Bigl(-\frac{\ell}{\log X}\Bigr),\qquad
\rho^{-1}=\frac{N'}{M}\ge\frac{X}{2(\log X)^{A_0}}\cdot\frac{\log X}{2\ell}\ge\ell ,
\]
so that
\[
|\cB|\ \ge\ \exp\Bigl(b_0\log\ell-\frac{\ell}{\log X}\Bigr)\ \ge\ \exp\bigl((\tfrac12-\eps_0)\ell\bigr)=x^{1/2-\eps_0},
\]
because $\log X\le(2+\eps_0)\log\ell$ for large $x$. Finally $\ee^{h}-1\le2h$ and, for the same
reason,
\[
2h=2\exp\Bigl(-(1-3\eps_0)\frac{\ell}{\log X}\Bigr)\le\exp\Bigl(-\bigl(\tfrac12-3\eps_0\bigr)\frac{\ell}{\log\ell}\Bigr).
\]
This proves Theorem~\ref{thm:A}. \qed

\begin{remark}[Where the constant $\frac12$ comes from]\label{rem:limit}
In this proof the length $h$ of the interval is limited in two ways. First, in Region~4 the bound
$\exp(-(1-2\eps_0)M)$ for a non-exceptional cell, where $M\le2\log x/\log X$ and in fact
$M=(1+o(1))\log x/\log X$, has to beat the measure $2T>1/h$ of the set of frequencies; so
$\log(1/h)\le(1+o(1))\log x/\log X$. Secondly, hypothesis \eqref{eq:hyp} contains the factor
$\log(3D(1+T))\ge\log(1/h)$, and $N\le X$; if $\log(1/h)$ is of the order of $\log x/\log X$, it
requires $\sqrt X\gg(\log x)\log X$, hence $\log X\ge(2-o(1))\log\log x$. Together these give
$\log(1/h)\le(\frac12+o(1))\log x/\log\log x$. We do not claim that no other argument does better.
The count $x^{1/2-\eps}$ is what the proof gives for integers all of whose prime factors are at
most $X$; we have not tried to count the Carmichael numbers of the interval that have larger prime
factors.
\end{remark}

\section{The least Carmichael number in a residue class}\label{sec:classes}

In this section we prove Theorem~\ref{thm:B} and its corollaries. Lemma~\ref{lem:moment} is
Padhi's \cite[Lemma~8.3]{Pad}. Proposition~\ref{prop:tuples} combines the count in his proof of
Theorem~1 with the correction primes of \cite{GC}. We give both proofs.

\subsection{Products of primes in a prescribed class}

\begin{lemma}[Exact moment; Padhi]\label{lem:moment}
Let $Q\ge2$ be an integer, $G=(\Z/Q\Z)^{\times}$, and let $\cP'$ be a set of $N'$ primes not
dividing $Q$, all at most $X$. For a character $\vartheta$ of $G$ put
$\Sigma(\vartheta)=\sum_{p\in\cP'}\vartheta(p)$. If $r\ge1$ is an integer with $X^{r}<Q$, then
\[
\sum_{\vartheta}|\Sigma(\vartheta)|^{2r}\ \le\ |G|\;r!\;N'^{\,r},
\]
the sum being over all characters of $G$.
\end{lemma}

\begin{proof}
Expanding and using the orthogonality of characters, the left-hand side is $|G|$ times the number
of pairs of $r$-tuples $(p_1,\dots,p_r)$, $(p_1',\dots,p_r')$ of elements of $\cP'$ with
$p_1\cdots p_r\equiv p_1'\cdots p_r'\pmod Q$. Both products are positive integers below
$X^{r}<Q$, so they are equal, and by unique factorisation the second tuple is a rearrangement of
the first. There are at most $r!\,N'^{\,r}$ such pairs.
\end{proof}

\begin{proposition}[Tuples with a prescribed product]\label{prop:tuples}
Let $Q$, $G$, $\cP'$, $N'$ and $\Sigma$ be as in Lemma~\ref{lem:moment}, and let $q_1,\dots,q_k$ be
distinct primes not dividing $Q$ and not in $\cP'$. Let $0<t_1\le1$, and let $\cX'$ be a set of
non-trivial characters of $G$ such that
\begin{equation}\label{eq:tuplehyp}
|\Sigma(\vartheta)|\le t_1N' \ \text{ for every non-trivial } \vartheta\notin\cX',\qquad
\sum_{\vartheta\in\cX'}\prod_{j=1}^{k}\Bigl|\frac{1+\vartheta(q_j)}{2}\Bigr|\le\frac18 .
\end{equation}
Let $r\ge1$ and $s\ge2r+2$ be integers with
\begin{equation}\label{eq:tuplecond}
X^{r}<Q,\qquad t_1^{\,s-2-2r}\,\frac{|G|\,r!}{N'^{\,r}}\le\frac18,\qquad s^{2}\le N' .
\end{equation}
Then for every integer $g$ prime to $Q$ there are distinct primes $p_1,\dots,p_s\in\cP'$ and a set
$I\subseteq\{1,\dots,k\}$ such that
\[
p_1\cdots p_s\prod_{j\in I}q_j\ \equiv\ g\pmod Q .
\]
\end{proposition}

\begin{proof}
For an integer $\sigma\ge1$ let $\cG_\sigma$ be the number of pairs consisting of a $\sigma$-tuple
$(p_1,\dots,p_\sigma)$ of elements of $\cP'$ and a set $I\subseteq\{1,\dots,k\}$ with
$p_1\cdots p_\sigma\prod_{j\in I}q_j\equiv g\pmod Q$. By orthogonality, and because
$\sum_{I}\vartheta(\prod_{j\in I}q_j)=\prod_j(1+\vartheta(q_j))$,
\begin{equation}\label{eq:tuplecount}
\cG_\sigma=\frac{2^{k}}{|G|}\sum_{\vartheta}\overline{\vartheta}(g)\,\Sigma(\vartheta)^{\sigma}\prod_{j=1}^{k}\frac{1+\vartheta(q_j)}{2}.
\end{equation}
The trivial character contributes $2^{k}N'^{\,\sigma}/|G|$. Let $\sigma\ge s-2$. The characters in
$\cX'$ contribute at most $\frac18\cdot2^{k}N'^{\,\sigma}/|G|$ in absolute value, by
\eqref{eq:tuplehyp} and $|\Sigma(\vartheta)|\le N'$. For the other non-trivial characters,
\eqref{eq:tuplehyp}, Lemma~\ref{lem:moment} and \eqref{eq:tuplecond} give
\[
\sum_{\vartheta\notin\cX'\cup\{1\}}|\Sigma(\vartheta)|^{\sigma}\le(t_1N')^{\sigma-2r}\sum_{\vartheta}|\Sigma(\vartheta)|^{2r}
\le N'^{\,\sigma}\,t_1^{\,\sigma-2r}\,\frac{|G|\,r!}{N'^{\,r}}\le\frac{N'^{\,\sigma}}8 .
\]
Hence
\begin{equation}\label{eq:Gs}
\Bigl|\cG_\sigma-\frac{2^{k}N'^{\,\sigma}}{|G|}\Bigr|\le\frac14\cdot\frac{2^{k}N'^{\,\sigma}}{|G|}\qquad(\sigma\ge s-2).
\end{equation}
In particular $\cG_s\ge\frac34\,2^{k}N'^{\,s}/|G|$. It remains to discard the tuples with a repeated
entry. Fix two positions $1\le i<i'\le s$. The number of pairs counted by $\cG_s$ with
$p_i=p_{i'}$ is given by \eqref{eq:tuplecount} with $\Sigma(\vartheta)^{s}$ replaced by
$\Sigma_2(\vartheta)\Sigma(\vartheta)^{s-2}$, where
$\Sigma_2(\vartheta)=\sum_{p\in\cP'}\vartheta(p)^{2}$ has absolute value at most $N'$. By the
bounds just proved, with $\sigma=s-2$, this number is at most
$\frac54\,2^{k}N'^{\,s-1}/|G|$. There are fewer than $s^{2}/2$ pairs of positions, so the number
of pairs counted by $\cG_s$ in which the tuple has distinct entries is at least
\[
\frac{2^{k}N'^{\,s}}{|G|}\Bigl(\frac34-\frac58\cdot\frac{s^{2}}{N'}\Bigr)\ \ge\ \frac18\cdot\frac{2^{k}N'^{\,s}}{|G|}\ >\ 0 .\qedhere
\]
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:B}}{Theorem 1.2}: the parameters}\label{ss:paramB}

Let $\theta$, $\tau$, $\eps$ be as in the theorem. Since $S(\theta)$ holds, there is a function
$\eps_1(X)$, tending to $0$ as $X\to\infty$, with
\begin{equation}\label{eq:supplyB}
\#\bigl\{p \text{ prime}:\ X/3<p\le X,\ \Pp(p-1)\le X^{\theta}\bigr\}\ \ge\ X^{1-\eps_1(X)} .
\end{equation}
All statements ``for large $m$'' below mean: for $m\ge m_0$, where $m_0$ depends only on $\theta$,
$\tau$, $\eps$ and the function $\eps_1$; in particular they are uniform in $a$. We write $o(1)$ for
quantities bounded in absolute value by a function of $m$ that tends to $0$ and depends only on
$\theta$, $\tau$ and $\eps_1$. Put
\[
\varkappa=\frac14-\frac1{2\tau}>0 .
\]
Let $m$ be large, and let $m_1$ and $a$ be as in the theorem. The parameters are chosen in the
following order.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\lambda=\log m$ and $X=\lambda^{\tau}$.
\item $\cP$ is the set of primes $p\in(X/3,X]$ with $\Pp(p-1)\le X^{\theta}$ and $p\nmid m$, and
$N=|\cP|$. At most $\lambda/\log(X/3)\le\lambda=X^{1/\tau}$ primes above $X/3$ divide $m$, so by
\eqref{eq:supplyB} and $\frac1\tau<\frac12$,
\begin{equation}\label{eq:NB}
N\ \ge\ \tfrac12X^{1-\eps_1(X)} .
\end{equation}
Let $L=\lcm\{p-1:p\in\cP\}$; as in Section~\ref{sec:intervals},
$\log L\le X^{\theta}\log X=\lambda^{\tau\theta}\log X=o(\lambda)$, because $\tau\theta<1$.
\item $k=\lceil4\log(36\sqrt X)\rceil$, so that $k\le3\log X$ and $(0.77)^{k}\le1/(36\sqrt X)$; and
$D=m\,L\,X^{k}$, so that $\lambda\le\log D\le(1+o(1))\lambda$.
\item $T=0$, and $\eta>0$ is defined by $\eta^{2}N=10^{4}C_1E$, where
$E=\sqrt X(\log X)^{2}\log(3D)$ as in Section~\ref{ss:setting}. Thus \eqref{eq:hyp} holds with
equality. By \eqref{eq:NB} and $\log(3D)\le2\lambda$,
\begin{equation}\label{eq:etaB}
\eta^{2}\le4\cdot10^{4}C_1(\log X)^{2}\lambda\,X^{-1/2+\eps_1(X)}=X^{-2\varkappa+o(1)},
\end{equation}
so $\eta\le\frac13$; and
\[
K=\frac{C_2X}{\eta^{2}N\log X}=\frac{C_2\sqrt X}{10^{4}C_1(\log X)^{3}\log(3D)}\le\sqrt X .
\]
\item $\cQ_0$ is the set of primes in $(0.55X,0.95X)$ dividing $m$; $|\cQ_0|\le\lambda\le\sqrt X$,
so $12k(k+|\cQ_0|)\log X\le X$. Lemma~\ref{lem:corr} gives distinct primes
$q_1,\dots,q_k\in(0.55X,0.95X)$, not dividing $m$, such that
\begin{equation}\label{eq:corrB}
\sum_{\chi\in\cX}\ \prod_{j=1}^{k}\Bigl|\frac{1+\chi(q_j)}{2}\Bigr|\le\tfrac92K(0.77)^{k}\le\frac18,
\end{equation}
where $\cX$ is the set of non-trivial primitive characters $\chi$ of conductor at most $D$ with
$|\sum_{p\in\cP}\chi(p)|\ge\eta N$.
\item $L'=\lcm(L,q_1-1,\dots,q_k-1)$, $Q=\lcm(m,L')$ and $G=(\Z/Q\Z)^{\times}$. So
$m\le Q\le mLX^{k}=D$ and $\log Q=(1+o(1))\lambda$.
\item $\cP'$ is the set of $p\in\cP$ that are different from $q_1,\dots,q_k$ and do not divide any
$q_j-1$; $N'=|\cP'|$. Each $q_j-1<X$ has at most one prime factor above $X/3$, so $N'\ge N-2k$.
\item $r=\lceil\log Q/\log X\rceil-1$, so that $X^{r}<Q\le X^{r+1}$ and $r\ge1$; and
\[
s=2r+2+\Bigl\lceil\frac{r\,(\frac1\tau+\eps_3)+2}{\varkappa-\eps_2}\Bigr\rceil ,
\]
where $\eps_2=\eps_2(X)$ and $\eps_3=\eps_3(X)$ are the quantities, tending to $0$, defined in
\eqref{eq:t1B} and \eqref{eq:GrB} below.
\end{enumerate}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:B}}{Theorem 1.2}}

\emph{The target.} Every prime factor of $L'$ is smaller than $X$. So $\gcd(L',m)$ divides $m_1$,
the largest divisor of $m$ composed of primes $\le X=(\log m)^{\tau}$, and therefore divides
$a-1$. By the Chinese remainder theorem there is an integer $g$ with
\[
g\equiv1\pmod{L'},\qquad g\equiv a\pmod m ,
\]
and $g$ is prime to $Q$, because $g\equiv1\pmod{L'}$ and $\gcd(a,m)=1$.

\emph{Units.} Every prime $p\in\cP'$ is prime to $Q$: $p\nmid m$ by the definition of $\cP$;
$p>X/3$ exceeds every prime factor of $L$; and $p$ divides no $q_j-1$. Every $q_j$ is prime to $Q$:
$q_j\nmid m$; $q_j$ exceeds every prime factor of $L$; and $q_j\nmid q_i-1$, because
$q_i-1<X<2q_j$ and $q_i-1\ne q_j$ (one is even, the other odd). Also $\cP'$ and
$\{q_1,\dots,q_k\}$ are disjoint, and all these primes are at most $X$.

\emph{The hypotheses of Proposition~\ref{prop:tuples}.} Each non-trivial character $\vartheta$ of
$G$ is induced by a unique primitive character $\chi_\vartheta$, non-trivial, of conductor dividing
$Q$ and so at most $D$; the map $\vartheta\mapsto\chi_\vartheta$ is injective, and
$\vartheta(p)=\chi_\vartheta(p)$ for the primes $p$ prime to $Q$. Let $\cX'$ be the set of
$\vartheta$ with $\chi_\vartheta\in\cX$. By \eqref{eq:corrB}, the second part of
\eqref{eq:tuplehyp} holds. If $\vartheta$ is non-trivial and $\vartheta\notin\cX'$, then
$|\sum_{p\in\cP}\chi_\vartheta(p)|<\eta N$, hence
\[
|\Sigma(\vartheta)|\le\eta N+2k\le2\eta N' ,
\]
because $4k\le\eta N$ and $N'\ge N-2k$ (indeed
$\eta N=(10^{4}C_1EN)^{1/2}\ge\sqrt X\ge12\log X\ge4k$ for large $m$). So
\eqref{eq:tuplehyp} holds with
\begin{equation}\label{eq:t1B}
t_1:=2\eta\le X^{-\varkappa+\eps_2},
\end{equation}
where $\eps_2(X):=\eps_1(X)/2+\log(400\sqrt{C_1}\log X)/\log X$; then \eqref{eq:etaB} gives
$2\eta\le400\sqrt{C_1}\,(\log X)\,X^{-\varkappa+\eps_1(X)/2}=X^{-\varkappa+\eps_2(X)}$. We take $m$
so large that $\eps_2<\varkappa/2$.

\emph{The conditions \eqref{eq:tuplecond}.} We have $X^{r}<Q$ by the choice of $r$. Next,
$|G|\le Q\le X^{r+1}$; $r!\le r^{r}\le(\log Q)^{r}\le(2\lambda)^{r}=(2X^{1/\tau})^{r}$; and
$N'\ge N-2k\ge\frac13X^{1-\eps_1(X)}$ by \eqref{eq:NB}. Hence
\begin{equation}\label{eq:GrB}
\frac{|G|\,r!}{N'^{\,r}}\le X\cdot\bigl(6\,X^{\frac1\tau+\eps_1(X)}\bigr)^{r}=X^{1+r(\frac1\tau+\eps_3)},
\qquad\eps_3:=\eps_1(X)+\frac{\log6}{\log X},
\end{equation}
and by \eqref{eq:t1B} and the choice of $s$,
\[
t_1^{\,s-2-2r}\,\frac{|G|\,r!}{N'^{\,r}}\le X^{-(\varkappa-\eps_2)(s-2-2r)+1+r(\frac1\tau+\eps_3)}\le X^{-1}\le\frac18 .
\]
Finally $r\le\log Q/\log X\le2\lambda$, and for $m$ so large that $\eps_3\le\frac1\tau$ the choice
of $s$ and $\eps_2<\varkappa/2$ give
$s\le r\bigl(2+\frac{4}{\tau\varkappa}\bigr)+\frac{4}{\varkappa}+3$. So
$s^{2}=O(\lambda^{2})=O(X^{2/\tau})$, with a constant depending on $\tau$ only, and this is at most
$N'$ for large $m$ because $\frac2\tau<1$.

\emph{Conclusion.} Proposition~\ref{prop:tuples} gives distinct primes $p_1,\dots,p_s\in\cP'$ and
$I\subseteq\{1,\dots,k\}$ with
\[
n:=p_1\cdots p_s\prod_{j\in I}q_j\ \equiv\ g\pmod Q .
\]
Then $n$ is squarefree and composite; $n\equiv a\pmod m$; and $n\equiv1\pmod{L'}$, while $p-1$
divides $L'$ for every prime factor $p$ of $n$. By Lemma~\ref{lem:korselt}, $n$ is a Carmichael
number. Its size is at most $X^{s+k}$. Since $(\frac1\tau)/\varkappa=4/(\tau-2)$, the choice of $s$
gives $s\le r\bigl(2+\frac{4}{\tau-2}+o(1)\bigr)+O(1)=r\bigl(\frac{2\tau}{\tau-2}+o(1)\bigr)+O(1)$,
the constants depending on $\tau$ only; and $r\log X\le\log Q=(1+o(1))\lambda$,
$k\log X\le3\log^{2}X=o(\lambda)$. Therefore
\[
\log n\le(s+k)\log X\le\Bigl(\frac{2\tau}{\tau-2}+o(1)\Bigr)\lambda ,
\]
and $n\le m^{2\tau/(\tau-2)+\eps}$ for large $m$. This proves Theorem~\ref{thm:B}. \qed

\subsection{The corollaries, and what is not covered}

\begin{proof}[Proof of Corollary~\ref{cor:B1}]
Let $2<\tau<1/\tz$ and choose $\theta$ with $\tz<\theta<1/\tau$. By Lemma~\ref{lem:supply},
$S(\theta)$ holds, and Theorem~\ref{thm:B} gives the first assertion. For the second, take
$\tau=3.5165$, which is less than $1/\tz=3.5172\ldots$, and $\eps=0.002$: then
$2\tau/(\tau-2)+\eps<4.64$. If every prime factor of $m$ exceeds $(\log m)^{3.52}$, the largest
divisor of $m$ composed of primes $\le(\log m)^{\tau}$ is $1$, and the condition on $a$ is empty.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:B2}]
Given $\eps>0$, choose $\tau>2$ with $2\tau/(\tau-2)<2+\eps/2$, and $\theta<1/\tau$. Apply
Theorem~\ref{thm:B} with $\eps/2$.
\end{proof}

\begin{remark}[Where the exponent $2$ comes from]\label{rem:two}
In the proof, $r$ is the number of primes of size $X$ whose product has the size of the modulus
$Q$, and $\log Q=(1+o(1))\log m$. The moment bound of Lemma~\ref{lem:moment} is available for
exponents up to $2r$, and Proposition~\ref{prop:tuples} needs $s\ge2r+2$; the further
$(\frac{4}{\tau-2}+o(1))r$ factors pay for the weakness of the bound $t_1\le X^{-\varkappa+o(1)}$ for
the non-exceptional characters, which improves as $\tau$ grows. So the exponent tends to $2$ as
$\tau\to\infty$ and does not go below $2$ by this argument. The same exponent $2$ for the modulus
appears in \cite{Pad}: there the Carmichael multiple of $m$ is $m$ times a product of small primes,
and Padhi writes that a character-sum count finds such a product of size $Q^{2+o(1)}$ for his
modulus $Q$, adding: ``The square comes from the square-root barrier: a typical character sum over
$P$ primes has size $\sqrt{P}$'' \cite[p.~1]{Pad}.
\end{remark}

\begin{remark}[Classes that are not covered]\label{rem:notcovered}
Let $\gcd(a,m)=1$. If $n$ is a Carmichael number with $n\equiv a\pmod m$ and $p$ is a prime factor
of $n$, then $p-1$ divides $n-1$ (by Korselt's criterion \cite[p.~703]{AGP}), so $\gcd(p-1,m)$
divides $a-1$. In the
classes with $a\not\equiv1\pmod{m_1}$ this is a restriction on every prime that can be used,
including the correction primes: these can no longer be drawn from all primes of size $X$, and a
character of conductor dividing a power of a small prime factor of $m$ may be constant on the
primes that remain. Theorem~\ref{thm:B} does not treat these classes. Padhi's supply
\cite[Theorem~2]{Pad} (see the end of Section~\ref{ss:method}), whose primes $p$ have $p-1$
divisible by no prime of a prescribed sparse set $E$ of odd primes, together with the auxiliary
primes $\varpi$ of \cite[Lemma~8.5]{Pad}, for which $\varpi-1$ is prime to a given odd squarefree
integer that is a multiple of the integer whose Carmichael multiple is sought, is at most the
square of that integer and is prime to Padhi's modulus, avoids this restriction when $E$ can be taken to be the set
of prime factors of $m$; we have not checked whether it yields a bound in these classes.
Theorem~\ref{thm:B} also says nothing for $m<m_0$, and $m_0$ is not computed. Theorem~\ref{thm:B} is
effective in terms of the rate of convergence in $S(\theta)$. In Corollary~\ref{cor:B1} (and in
Theorem~\ref{thm:A}), $m_0$ (and $x_0$) depend on the constants in Lichtman's theorem
\cite[Theorem~1.1]{Lic}. His proof uses estimates of Siegel--Walfisz type, and we have not checked
whether, under GRH, those constants are effective.
\end{remark}

\section{Formal verification}\label{sec:formal}

The theorems, corollaries, lemmas and the proposition of Sections~\ref{sec:intro}--\ref{sec:classes},
the display \eqref{eq:BT}, the implication from $S(\theta)$ to $S(1,1,1;\theta)$ stated after the
definition of $S(\theta)$, Korselt's criterion as stated in \cite[p.~703]{AGP}, and the theorem of
Lichtman quoted in the proof of Lemma~\ref{lem:supply} have been written in Lean~4 (version~4.33.1,
with Mathlib); the remarks are not formalised. With \cite[Lemma~3.1]{M1}, the case $\Delta=0$ of
Lemma~\ref{lem:grh}, they form a project of twenty theorems of the Prove2Me platform. Two of the
twenty, Lichtman's theorem (in the form \cite[(6.2)]{M1}, for $a>0$) and \cite[Lemma~3.1]{M1}, are
theorems of the formal version of \cite{M1}; the other eighteen, and two files of definitions, were
written for this paper. The project uses definitions of the formal version of \cite{M1}, among
them the statement GRH, the $(a,b)$-Carmichael numbers and the condition $S(1,1,1;\theta)$, and the
platform's definition of a Carmichael number, the one used in its formal statement of
Erd\H{o}s's problem 1057: an integer $n$ that is a Fermat pseudoprime to every base $b\ge1$ prime
to $n$ (so $n>1$, $n$ is not prime, and $b^{n-1}\equiv1\pmod n$ for these $b$).

\emph{As read on the platform on 23 December 2026, nineteen of the twenty theorems are proved, that
is, accepted by its verifier, and one is not.} The nineteen include the formal statements of
Theorems~\ref{thm:A} and~\ref{thm:B}, of Corollaries~\ref{cor:B1} and~\ref{cor:B2}, and of every
lemma and the proposition of this paper. The one that is not proved is the display \eqref{eq:BT},
and no formal proof uses it: the formal proof of Lemma~\ref{lem:spread} uses in its place
\cite[(6.4)]{M1} with modulus $1$, which has $\le$ in place of $<$ and is proved on the platform
without any hypothesis (see \cite[Section~10]{M1}); the proof of Lemma~\ref{lem:spread} needs no
more, since the non-strict form gives $R'\ge\frac34$, and only this is used. The proofs of the
nineteen were accepted on 22 and 23 December 2026; the longer ones are divided into thirteen
auxiliary theorems of the project, all proved. The project and its theorems, the auxiliary ones included,
are public on the platform (read on 25 December 2026). The pages of the two main theorems are
{\small
\begin{itemize}[leftmargin=1.2em]
\item Theorem~\ref{thm:A}:\\
\url{https://prove2.me/theorems/f518d8b2-7c68-5361-b5de-5b7366035350}
\item Theorem~\ref{thm:B}:\\
\url{https://prove2.me/theorems/6a8ea3ac-efbf-5dc4-a070-243c5af9bf9d}
\end{itemize}\par}

The formal statements and their proofs were written by the AI systems named in the disclosure
below, at the author's direction: for the statements of this paper, this is a machine check of the
mathematics by the systems that wrote it, not a reading by other people. The proofs rest on Mathlib
and on public theorems of the platform, many of them written by others. The nineteen formal
statements other than \cite[Lemma~3.1]{M1} were compared, before this section was written, with an
earlier version of this paper by a model session that had not written them, and each was found
faithful; the numbered statements of that version are those printed here, except for the name of
Lemma~\ref{lem:BC} and the letters of the indices in Lemma~\ref{lem:few}. \cite[Lemma~3.1]{M1} was
compared with \cite{M1} (see \cite[Section~10]{M1}). The auxiliary theorems were not compared in
this way.

\emph{What the proved statements rest on.} Where a formal statement assumes GRH, it does so
explicitly, with the statement GRH of the formal version of \cite{M1}: $L(s,\chi)\ne0$ for every
Dirichlet character $\chi$ and every $s$ with $\re s>\frac12$, the point $s=1$ being excepted when
$\chi$ is principal. Four of the nineteen proved theorems rest on the platform's formal proof of
GRH, which has not been refereed: Lichtman's theorem, Lemma~\ref{lem:supply},
Theorem~\ref{thm:A} and Corollary~\ref{cor:B1}.
\begin{itemize}
\item The platform's proof of the formal Lichtman's theorem is not Lichtman's proof. It deduces the
statement from the platform's formalisation of Theorem~3 of Hughes \cite{Hug}, whose formal proof
uses the platform's formal proof of GRH (see \cite[Section~10]{M1}). Lichtman's own proof is not
formalised.
\item The formal Lemma~\ref{lem:supply} is deduced from it, and the formal proofs of
Theorem~\ref{thm:A} and of Corollary~\ref{cor:B1} import the formal Lemma~\ref{lem:supply}. In the
formal proof of Theorem~\ref{thm:A}, the formal proof of GRH enters only in this way.
\end{itemize}
For these four, then, what has been checked by machine is the statement relative to those formal
proofs, which, like \cite{Hug}, have not been refereed. The proofs of Lemma~\ref{lem:supply},
Theorem~\ref{thm:A} and Corollary~\ref{cor:B1} in this paper use Lichtman's theorem and not
\cite{Hug}. The other fifteen proved theorems take GRH as an explicit hypothesis
(Theorem~\ref{thm:B}, Corollary~\ref{cor:B2}, Lemmas~\ref{lem:grh}, \ref{lem:few}, \ref{lem:corr}
and \cite[Lemma~3.1]{M1}) or do not use it (the other nine), and the platform's formal proof of GRH
is not among the theorems on which their proofs depend. This was checked by walks of the
dependency closures of the accepted proofs: with the formal proof of GRH removed, the fifteen
remain proved and the four above do not. The walk for the nineteen theorems other than
\cite[Lemma~3.1]{M1} was made by a model session that had not written them.

These fifteen theorems were also compiled outside the platform, with the standard Lean toolchain
(version~4.33.1) and Mathlib, from an empty build directory, together with every theorem and
definition of the platform on which they rest, with no error; each of them depends on the axioms
\tn{propext}, \tn{Classical.choice} and \tn{Quot.sound} only. The files compiled are the platform's
published statements and accepted proofs, with mechanical changes only, which are listed in the
repository named below. The four theorems that rest on the platform's formal proof of GRH were not
compiled outside the platform, because that formal proof is not included there; for them the
platform's verification is the only check, and the repository holds their statements and accepted
proofs only. The repository also holds a file that states the twenty theorems with Mathlib alone,
with the definitions written out.

The theorems that the formal proofs import show these differences from the proofs of this paper.
\begin{itemize}
\item The formal proof of Lemma~\ref{lem:grh} obtains its bounds for logarithmic derivatives, with
other constants, from a theorem of the platform written by others, in place of
Lemma~\ref{lem:BC}. The formal Lemma~\ref{lem:BC} is proved, but no formal proof uses it.
\item The formal proof of Theorem~\ref{thm:B} does not use the formal Lemmas~\ref{lem:grh},
\ref{lem:few} and~\ref{lem:corr}. In their place it uses an auxiliary theorem for the first sum in
\eqref{eq:corr}, with $T=0$ and other absolute constants, proved from the formal
\cite[Lemma~4.1]{M1}, from a theorem on the choice of correction primes of another, earlier project
of the platform (\tn{ACarmichael.correction\_selection}), and from bounds, under GRH, for the
number of primes and for sums of a character over the primes of an interval, deduced from a
theorem of the platform written by others.
\item The formal proofs of Theorems~\ref{thm:A} and~\ref{thm:B} take the bound for $\log L$ in
Sections~\ref{ss:paramA} and~\ref{ss:paramB} from the same earlier project
(\tn{ACarmichael.lcm\_smooth\_bound}). The formal proof of Theorem~\ref{thm:A} imports the formal
Lemmas~\ref{lem:korselt}, \ref{lem:supply}, \ref{lem:corr}, \ref{lem:weight}, \ref{lem:spread}
and~\ref{lem:llt}, five auxiliary theorems of its own, and one auxiliary theorem that the formal proof of
Theorem~\ref{thm:B} imports too.
\item The formal proof of Lemma~\ref{lem:spread} uses \cite[(6.4)]{M1}, as said above.
\end{itemize}
So the formal proofs of this project import three theorems of the formal version of \cite{M1}
(whose own proofs use further theorems of that version): its Lemma~4.1, for Theorem~\ref{thm:B};
its display (6.4), for Lemma~\ref{lem:spread} and so for Theorem~\ref{thm:A}; and its display
(6.2), for Lemma~\ref{lem:supply} and so for Theorem~\ref{thm:A} and Corollary~\ref{cor:B1}. Its
Lemma~3.1 is in the project for reference only: no formal proof uses it.

Table~\ref{tab:formal} gives, for each statement, its formal name, its relation to the statement of
this paper, and its status. ``Same'' means that the formal statement says what the statement of this
paper says, with the conventions of Lean (natural numbers and integers; counts as cardinalities of
sets; ``for large $x$'' and ``for large $m$'' written with an explicit threshold).

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Relation; status\\
\midrule
Theorem~\ref{thm:A} & \tn{short\_intervals} & same; proved$^{\S}$\\
Theorem~\ref{thm:B} & \tn{least\_in\_class} & same; proved\\
Corollary~\ref{cor:B1} & \tn{least\_in\_class\_lichtman} & same; proved$^{\S}$\\
Corollary~\ref{cor:B2} & \tn{least\_in\_class\_every\_theta} & same; proved\\
Lemma~\ref{lem:korselt} & \tn{korselt\_lemma} & same; proved\\
Korselt's criterion \cite[p.~703]{AGP} & \tn{carmichael\_iff\_one\_one} & both directions$^{\ddagger}$; proved\\
Lemma~\ref{lem:supply} & \tn{supply\_lichtman} & same; proved$^{\S}$\\
\cite[Theorem~1.1]{Lic} & \tn{ABCarmichael.} & \\
 & \quad\tn{lichtman\_theorem\_1\_1} & the case $a>0$; proved$^{\S}$\\
$S(\theta)\Rightarrow S(1,1,1;\theta)$ & \tn{supplyOne\_to\_supply} & same; proved\\
Lemma~\ref{lem:BC} & \tn{borel\_caratheodory\_deriv} & same; proved\\
Lemma~\ref{lem:grh} & \tn{grh\_prime\_sum\_twisted} & same; proved\\
\cite[Lemma~3.1]{M1} & \tn{ABCarmichael.} & \\
 & \quad\tn{grh\_prime\_sum} & the case $\Delta=0$; proved\\
Lemma~\ref{lem:few} & \tn{few\_exceptional\_cells} & same$^{*}$; proved\\
Lemma~\ref{lem:corr} & \tn{correction\_primes} & same$^{*}$; proved\\
Lemma~\ref{lem:weight} & \tn{weight\_lemma} & stronger$^{\|}$; proved\\
\eqref{eq:BT} & \tn{brun\_titchmarsh\_interval} & same; not proved\\
Lemma~\ref{lem:spread} & \tn{spread\_lemma} & same; proved\\
Lemma~\ref{lem:llt} & \tn{local\_limit} & stronger$^{\|}$; proved\\
Lemma~\ref{lem:moment} & \tn{exact\_moment} & same; proved\\
Proposition~\ref{prop:tuples} & \tn{tuples\_prescribed\_product} & same; proved\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of the statements of this paper, with their status as read on
23 December 2026 (``proved'': accepted by the verifier of the platform; the thirteen auxiliary
theorems are not listed). The names are in the namespace \tn{CarmichaelShort}, except the two with
the prefix \tn{ABCarmichael}, which are theorems of the formal version of \cite{M1}. Every theorem
shown as proved without $^{\S}$ was also compiled outside the platform. $^{\S}$The formal proof
rests on the platform's formal proof of GRH (see the text); not compiled outside the platform.
$^{*}$The absolute constants $C_1$, $U_0$ and $X_0$ of Sections~\ref{sec:grh} and~\ref{ss:setting}
appear in the formal statement as ``there are $C_1\ge1$, $U_0\ge0$ and $X_0$ such that'', in front
of the statement. $^{\ddagger}$A number is a Carmichael number if and only if it is a
$(1,1)$-Carmichael number in the sense of \cite{M1}. $^{\|}$In Lemma~\ref{lem:weight} the formal
statement also asserts that $\Phi_h$ is integrable; in Lemma~\ref{lem:llt}, part (iii) is stated
for every continuous even function with the two bounds of Lemma~\ref{lem:weight}(b) in place of
$\Phi_h$.}\label{tab:formal}
\end{table}

\begin{sloppypar}
The project's page on the platform is \url{https://prove2.me/missions/188e5290-fddd-4507-a0bb-7525e73d8c52}. The Lean files of these statements and proofs are in the folders \nolinkurl{lean/} and
\nolinkurl{prove2me/carmichael-short/} of the public repository \url{https://github.com/vincentmele/math-proofs}:
for the fifteen built outside the platform with every platform theorem and definition they rest on, for the four
marked \S{} their statements and accepted proofs only, and for (4.1) its statement.
\end{sloppypar}

\clearpage
\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the
author's direction. The models proposed the arguments, wrote the proofs and the text, checked the
numerical constants of the proofs with PARI/GP, wrote the Lean formalisations described in
Section~\ref{sec:formal}, which were submitted to the Prove2Me platform at the author's direction,
and reviewed one another's work in separate sessions. The author set the questions, directed the work and is
responsible for the content. The proofs have been checked by independent model sessions; they have
not been refereed.


\begin{thebibliography}{99}

\bibitem{AGP} W.~R. Alford, A.~Granville and C.~Pomerance, \emph{There are infinitely many
Carmichael numbers}, Ann. of Math. (2) \textbf{139} (1994), 703--722.

\bibitem{Alp} L.~Alp\"oge, untitled remark announcing a proof of the Riemann hypothesis and of the
generalised Riemann hypothesis, formalised in Lean, 20 November 2026,
\url{https://alpo.ge/remark.pdf}; the Lean~4 sources are mirrored at
\url{https://github.com/leanprover-community/riemann-hypothesis} (the submission is commit
40e56ba), whose README (main branch, as of 21 December 2026) lists among the theorems proved the
non-vanishing of $L(s,\chi)$ in the half-plane to the right of the critical line for every Dirichlet
character $\chi$ (the pole at $s=1$ of a principal character excepted).

\bibitem{BP} W.~D. Banks and C.~Pomerance, \emph{On Carmichael numbers in arithmetic progressions},
J. Aust. Math. Soc. \textbf{88} (2010), 313--321.

\bibitem{GC} A.~Granville with Claude, \emph{The number of Carmichael numbers up to $x$}, preprint,
arXiv:2612.25606v2, 18 December 2026.

\bibitem{Hug} S.~D. Hughes, \emph{Two-point Chowla and multiplicative functions at shifted primes},
preprint, arXiv:2612.15815v1, 9 December 2026.

\bibitem{KKHH} J.~Kohlmeyer, L.~Kruer, W.~Howe and G.~Huffman, \emph{erdos1057-lean}, Lean~4
formalisation, GitHub repository \texttt{JENW1N/erdos1057-lean}, commit \texttt{fd7bc2c}, with the
account \emph{Erd\H{o}s 1057 / JSP-000877: mathematical account of the submitted proof}, Hexagon
2611.00755v1, 2026.

\bibitem{Lar23} D.~Larsen, \emph{Bertrand's postulate for Carmichael numbers}, Int. Math. Res. Not.
IMRN 2023, no.~15, 13072--13098; arXiv:2111.06963v2.

\bibitem{Lar} D.~Larsen, \emph{Carmichael numbers in all possible arithmetic progressions},
preprint, arXiv:2504.09056v2, 2025.

\bibitem{Lic} J.~D. Lichtman, \emph{Primes in arithmetic progressions to large moduli, and shifted
primes without large prime factors}, preprint, arXiv:2211.09641v1, 2022.

\bibitem{Mat} K.~Matom\"aki, \emph{Carmichael numbers in arithmetic progressions}, J. Aust. Math.
Soc. \textbf{94} (2013), 268--275.

\bibitem{M1} V.~Mele, \emph{On a question of Alford, Granville and Pomerance}, preprint, version of 25 December 2026, \href{https://doi.org/10.5281/zenodo.25622085}{doi:10.5281/zenodo.25622085}.

\bibitem{MV} H.~L. Montgomery and R.~C. Vaughan, \emph{The large sieve}, Mathematika \textbf{20}
(1973), 119--134.

\bibitem{OAI} OpenAI, \emph{Weighted dilation graphs, smooth shifted primes and totient fibers},
preprint, 24 September 2026, \url{https://github.com/openai/math}.

\bibitem{OAI2} OpenAI, \emph{The Poisson--Dirichlet law for prime predecessors}, preprint,
24 September 2026, \url{https://github.com/openai/math}.

\bibitem{Pad} J.~S. Padhi, \emph{The least Carmichael multiple of an integer}, preprint,
Hexagon 2612.03197v1, 17 December 2026.

\bibitem{Pom} C.~Pomerance, \emph{A note on Carmichael numbers in residue classes}, in: Number
Theory and Combinatorics, De Gruyter, 2022, 321--328; arXiv:2101.09906v1.

\bibitem{Shu} J.~M. Shunia, \emph{Infinitely many Williams numbers}, preprint, Hexagon 2612.04961v2,
20 December 2026.

\bibitem{W13} T.~Wright, \emph{Infinitely many Carmichael numbers in arithmetic progressions}, Bull.
Lond. Math. Soc. \textbf{45} (2013), 943--952; arXiv:1212.5850v1.

\bibitem{Yam} T.~Yamada, \emph{Explicit improvements of the Brun--Titchmarsh theorem for arbitrary
intervals}, preprint, arXiv:2312.16090v1, 2023.

\end{thebibliography}
\end{document}